\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tikz}
\definecolor{gridteal}{HTML}{006D66}
\usepackage{lmodern}
\usepackage{array,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[colorlinks=true,hypertexnames=false,linkcolor=gridteal,citecolor=gridteal,urlcolor=gridteal]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\tow}{\operatorname{tow}}

\newcommand{\rad}{\mathcal R}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\definecolor{ink}{HTML}{163650}
\definecolor{warm}{HTML}{A4451F}
\hypersetup{pdftitle={A Sharp Gap and a Continuum of Complexities on Grids with Random Inputs},pdfauthor={Sebastian Ben Daniel}}
\begin{document}
\begin{center}
{\LARGE\bfseries A Sharp Gap and a Continuum of Complexities\\[4pt] on Grids with Random Inputs\par}
\vspace{5mm}
{\large Sebastian Ben Daniel}\\[2pt]
{\small Ben-Gurion University of the Negev\\ \texttt{sebastia@post.bgu.ac.il}}\\[6pt]
January 2027
\end{center}
\begin{abstract}
What can a distributed algorithm gain from knowing the distribution of its input? We study locally checkable labeling problems on an oriented $d$-dimensional torus with $n=N^d$ sites. Each site sees the input and independent private randomness within radius $r$. All constraints must hold simultaneously with probability at least $1/2$.

For any fixed full-support iid input law, either $O(\log^*n)$ rounds suffice on \emph{every} input, or random inputs require $\Omega((\log n)^{1/d})$ rounds. This gap is sharp for every $d\ge2$, even with one fair input bit and a range-one verifier that admits a solution on every input.

Above the gap, for each $d\ge2$, one fixed problem realizes a continuum of complexities. With independent Bernoulli$(p)$ inputs, its optimal radius is
\[
 \begin{cases}
 \Theta(N) & 0<p\le 1/2,\\[2pt]
 \Theta\big((\log n)^{1/(d\log_2(2p))}\big) & 1/2<p<1.
 \end{cases}
\]
We determine how the transition depends on $n$ when $p$ approaches $1/2$. In this regime, requiring success $1-1/n$ can increase the radius from $o(N)$ to $\Theta(N)$. With fair bits alone, different problems realize every rational power of $\log n$ above the gap and radii $\exp(\Theta((\log n)^\theta))$ for all rational $0<\theta<1$. For polynomial radii the answer is exact. Some problem with fair bits has radius $n^{\gamma+o(1)}$, where $0<\gamma<1/d$, if and only if $\gamma$ is the limit of a computable sequence of rationals. Another fixed problem attains every real $\gamma$ in this interval as $p$ varies.

The construction uses local constraints to enforce a common but freely chosen length. Chains of cubes with decreasing ranks let a witness serve sites at distances quadratic in that length. For the lower bound, two distant sites independently recover the chosen length on an auxiliary torus. Agreement forces one particular length to work with high probability.

On $\Z^d$, $d\ge2$, the same construction gives a problem with optimal local error $\exp(-\Theta(r^d))$ and no exact measurable translation-equivariant solution. This order in the exponent is optimal for iid inputs on a finite alphabet.
\end{abstract}

\section{Introduction}

Consider a distributed problem on a grid in which each site receives one bit. The graph, the legal outputs and the test for correctness are fixed. Only the probability $p$ that an input bit is one changes. Can that change the number of rounds by a polynomial factor? Can it change the exponent of a polylogarithmic running time continuously?

Both phenomena occur in a single problem. This is striking on grids because, for worst-case inputs, every locally checkable problem solvable in sublinear time in the side length can already be solved in $O(\log^*n)$ rounds \cite{bhk,gr,grb}. We determine how much of that gap survives when the inputs are random. We also identify a relation between the frequency of local patterns and the radius needed to produce one globally consistent output.

\paragraph{Model.}
Write $\T_N=(\Z/N\Z)^d$ and $n=N^d$, with $d$ fixed. The coordinate directions and their signs are distinguished. Write $\Lambda_r(v)$ for the closed sup-norm ball of integer radius $r$ at $v$, and $\Lambda_r=\Lambda_r(0)$. A \emph{task} has finite input and output alphabets and a fixed translation-invariant constraint on the inputs and outputs in $\Lambda_w(v)$. We require this constraint at every site. Call a task \emph{total} if every input on every torus of side at least three has a valid labeling.

A radius-$r$ rule applies the same measurable function at every site to inputs $X$ and private uniform $[0,1]$ marks $U$ in $\Lambda_r(v)$. The marks are iid and independent of $X$. The rule may depend on $N$ and the input law. There are no identifiers, absolute coordinates or shared random bits. Up to constants depending on $d$, radius measures rounds with unbounded messages. The \emph{optimal radius} $\rad_n$ is the least $r$ giving probability at least $1/2$ of satisfying all constraints, jointly over $X,U$. It is infinite if no such rule exists. In the worst case the same rule must attain this probability over $U$ on each fixed input. A total task has worst-case radius at most $\lfloor N/2\rfloor$. The whole torus is then visible, and the site of minimum mark gives a common origin almost surely.

Unless specified otherwise, input symbols are iid with a fixed law. We use natural logarithms except for $\log_2$ and the binary iterated logarithm $\log^*$. Bounds in $n$ are along $n=N^d$.

\subsection{The gap and the effect of one bit}

\begin{theorem}[Sharp gap]\label{thm:torus}
For every $d\ge1$, every task and every full-support input law, exactly one of the following holds for all sufficiently large $N$.
\begin{enumerate}
\item[(a)] Rules of radius $O(\log^*n)$ succeed with probability at least $1-1/n$ on every input.
\item[(b)] $\rad_n\ge c(\log n)^{1/d}$ for a constant $c>0$.
\end{enumerate}
For each $d\ge2$ there is a total range-one task with one fair bit per site attaining $\rad_n=\Theta((\log n)^{1/d})$ and worst-case radius $\Theta(N)$. Its upper bound on random inputs holds with success probability $1-1/n$.
\end{theorem}

A single sufficiently large $n$ with $\rad_n\le c_0(\log n)^{1/d}$ suffices for (a), for a small constant $c_0$ depending on the law and the task. Within (a), random inputs and worst-case inputs also agree on the distinction between bounded radius and $\Theta(\log^* n)$ (Proposition~\ref{prop:below}).

\paragraph{Identifiers.}
The lack of identifiers does not matter, and neither does the value $1/2$. For a fixed input law any fixed success probability in $(0,1)$ gives the same bounds with other constants. Now let the sites have unique identifiers from $[n^c]$ for a fixed $c\ge3$, as in the LOCAL model. In case (a) there is then a deterministic algorithm that never fails on large tori, since Proposition~\ref{prop:lll} uses nothing but the identifiers. Conversely, suppose that a randomized algorithm succeeds on a random input with probability at least $q_0$ for every assignment of identifiers. Let each site draw its identifier from its mark. The identifiers are distinct with probability at least $1-1/n$, so this is a rule in our model with success probability at least $q_0-1/n$. Hence the lower bounds for constant success probability, on random and on worst-case inputs, also hold with identifiers.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\foreach \y/\name in {0/{iid input},0.98/{Worst case}} {
 \node[anchor=east] at (-.18,\y) {\name};
 \draw[ink,->] (0,\y)--(11.9,\y);
 \foreach \x/\lab in {.38/1,2.45/{\log^* n},11.07/N}{
   \draw[ink] (\x,\y-.07)--(\x,\y+.07);
   \node[below] at (\x,\y-.05) {$\lab$};
 }
}
\draw[line width=4pt,ink!26] (2.51,.98)--(11.01,.98);
\draw[line width=4pt,ink!26] (2.51,0)--(5.68,0);
\node[above,ink] at (6.7,1.02) {gap};
\node[above,ink] at (4.1,.04) {gap};
\fill[gridteal] (5.74,0) circle (2.4pt);
\fill[gridteal] (11.07,.98) circle (2.4pt);
\node[below] at (5.74,-.05) {$(\log n)^{1/d}$};
\draw[gridteal,dashed,->] (10.89,.88)--(5.90,.06);
\node[fill=white,text=gridteal,inner sep=1.4pt] at (8.38,.46) {same task};
\end{tikzpicture}
\end{center}

\begin{theorem}[One task, varying bias]\label{thm:spectrum}
For each $d\ge2$ there is a total range-one task with one input bit such that, for each fixed $0<p<1$,
\[
 \rad_n(p)=
 \begin{cases}
  \Theta(N) & 0<p\le1/2,\\[2pt]
  \Theta\big((\log n)^{1/(d\log_2(2p))}\big) & 1/2<p<1.
 \end{cases}
\]
More precisely, put $\beta_+(p)=\max\{0,d\log_2(2p)\}$. For $p$ in any compact subinterval of $(0,1)$ and $s=1+\rad_n(p)$ we have, uniformly in $p$,
\begin{equation}\label{eq:uniform}
             1+\log(N/s)\ \asymp\ s^{\beta_+(p)} .
\end{equation}
\end{theorem}

The same verifier realizes every real exponent $\alpha>1/d$ by setting $p=2^{-1+1/(d\alpha)}$. The uniform estimate also resolves the transition when the input law varies with the size.

\begin{corollary}[Bias approaching the transition]\label{cor:crossover}
Let $p_n\to1/2$. The task in Theorem~\ref{thm:spectrum} has $\rad_n(p_n)=\Theta(N)$ exactly when $\beta_+(p_n)\log n=O(1)$, and $\rad_n(p_n)=o(N)$ exactly when $\beta_+(p_n)\log n\to\infty$. In particular, for fixed $z>0$ and large $n$ choose
\[
 p_n=\tfrac12\,2^{z\log\log n/\log n}.
 \qquad\text{Then}\qquad
 \rad_n(p_n)=N^{\min\{1,1/z\}+o(1)}.
\]
For $0<z<1$ the radius is $N\exp(-\Theta((\log n)^z))$, whereas success probability $1-1/n$ requires radius $\Theta(N)$.
\end{corollary}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
\begin{scope}
\node[font=\small\bfseries,ink] at (3,2.78) {Fixed input bias};
\draw[->,ink] (0,0)--(6.38,0) node[right] {$p$};
\draw[->,ink] (0,0)--(0,2.49);
\draw[dashed,black!35] (0,2.12)--(6,2.12)--(6,0);
\draw[gridteal,line width=1.4pt] (0,0)--(3,0);
\draw[gridteal,line width=1.4pt,domain=3:6,samples=80,variable=\x] plot (\x,{2.12*ln(\x/3)/ln(2)});
\foreach \x in {0,6} \draw[gridteal,fill=white] (\x,{2.12*\x/6}) circle (1.8pt);
\fill[gridteal] (3,0) circle (2pt);
\node[left] at (0,2.12) {$1$};
\node[below] at (0,0) {$0$};
\node[below] at (3,0) {$1/2$};
\node[below] at (6,0) {$1$};
\node[text=gridteal] at (1.62,1.34) {$\beta_+(p)/d$};
\end{scope}
\begin{scope}[xshift=8cm]
\node[font=\small\bfseries,ink] at (3,2.78) {Bias tending to $1/2$};
\draw[->,ink] (0,0)--(6.38,0) node[right] {$z$};
\draw[->,ink] (0,0)--(0,2.49);
\draw[dashed,black!35] (1.5,0)--(1.5,2.12);
\draw[warm,line width=1.4pt] (0,2.12)--(1.5,2.12);
\draw[warm,line width=1.4pt,variable=\x,domain=1.5:6.25,samples=100] plot (\x,{3.18/\x});
\draw[warm,fill=white] (0,2.12) circle (1.8pt);
\fill[warm] (1.5,2.12) circle (2pt);
\foreach \x in {0,1,2,3,4} \node[below] at ({1.5*\x},0) {$\x$};
\node[left] at (0,2.12) {$1$};
\node[text=warm] at (4.22,1.98) {$\min\{1,1/z\}$};
\end{scope}
\end{tikzpicture}
\caption{One verifier in two regimes. Left, the reciprocal power of $\log n$ divided by $d$, set to zero in the linear regime. Right, the limiting exponent of $N$ for the biases in Corollary~\ref{cor:crossover}. The two vertical axes measure different exponents.}
\label{fig:transition}
\end{figure}

\subsection{What can happen under a fixed law?}
In the next result even the input distribution stays fixed. The verifier varies with the desired complexity.

\begin{theorem}[Fair bits]\label{thm:fair}
Let $d\ge2$. With independent fair input bits, total range-one tasks of worst-case radius $\Theta(N)$ realize each of the following bounds.
\begin{enumerate}
\item $\rad_n=\Theta((\log n)^\alpha)$ for each rational $\alpha>1/d$.
\item For every rational $0<\theta<1$ and $0<\gamma<1/d$, some task satisfies
\[
  \exp\big(c_{d,\theta}\gamma(\log n)^\theta\big)
    \ \le\ \rad_n\ \le\
  \exp\big(\gamma(\log n)^\theta\big)
\]
for all large $N$, where $c_{d,\theta}>0$ is independent of $\gamma$.
\end{enumerate}
\end{theorem}

The radii in the second part exceed every polylogarithm and are subpolynomial. For polynomial radii we can say exactly which exponents occur. Call a real number \emph{limit-computable} if a program prints a sequence of rationals converging to it. No rate of convergence is required. Relative to a finite law $\mu$, the program may query the binary digits of the probabilities, with terminating expansions for dyadic numbers.

\begin{theorem}[Polynomial radii]\label{thm:q18}
Fix $d\ge2$ and $0<\gamma<1/d$.
\begin{enumerate}
\item There is one total range-one task, depending only on $d$, such that for every fixed $p\in(0,1)$ and independent Bernoulli$(p)$ input bits
\begin{equation}\label{eq:q18bias}
 \rad_n=n^{\gamma(p)+o(1)},\qquad
 \gamma(p)=\left(d+\frac{3^d}{2\log 2}\,\frac{p}{1-p}\right)^{-1}.
\end{equation}
So $p/(1-p)=2(\log 2)(1/\gamma-d)/3^d$ gives the exponent $\gamma$.
\item Fix a full-support iid law $\mu$ on a finite alphabet with at least two symbols. Some task has $\rad_n=n^{\gamma+o(1)}$ if and only if $\gamma$ is limit-computable relative to $\mu$. In this case there is a total range-one task. For fair bits the condition is ordinary limit computability.
\end{enumerate}
All these tasks have worst-case radius $\Theta(N)$.
\end{theorem}

With fair bits every rational and every computable $\gamma$ occurs, and so do some noncomputable numbers. No fixed law gives all real exponents, since there are only countably many tasks. For $d=1$ there are no polynomial radii other than linear ones (Proposition~\ref{prop:q18cycle}).

Theorem~\ref{thm:prescribe} returns to polylogarithmic radii. On a compact interval of biases the reciprocal polylogarithmic exponent, set to zero in the linear regime, can approximate any continuous function into $[0,d]$. A single task can switch regimes exactly $J$ times for any prescribed positive integer $J$.

\paragraph{Local error on the infinite grid.}
On $\Z^d$ define $D_r$ as the infimum, over all radius-$r$ rules, of the probability of a violation at the origin. An \emph{exact solution} is a measurable translation-equivariant function of $(X,U)$ satisfying all constraints almost surely. It may inspect the entire configuration. Does very small local error imply such a solution?

\begin{theorem}[Threshold for exact solvability]\label{thm:threshold}
Let $d\ge1$ and suppose every symbol in the support of the iid input has probability at least $\alpha>0$. For some $\eps_d>0$, the inequality
\[
 D_r<\eps_d\,\frac{\alpha^{(2(r+w)+1)^d}}{(r+w+1)^d}
\]
at any one radius $r\ge0$ implies an exact solution. For $d\ge2$ the sharp example in Theorem~\ref{thm:torus} admits valid labelings for every input on $\Z^d$, has no exact solution under fair bits, and satisfies $D_r=\exp(-\Theta(r^d))$.
\end{theorem}

\subsection{Proof ideas}
\paragraph{From random inputs to every input.}
If the entire torus is correct with probability $1/2$, packing disjoint views bounds a single constraint's failure probability by $O((r+w+1)^d/n)$. Below the gap each individual input pattern in such a view has probability at least $n^{-1/2}$. Even the worst conditional error over patterns is then small enough to fix the random choices locally. One successful size supplies a constant-radius rule to which we apply this argument on all larger tori.

\paragraph{Why two length scales matter.}
Imagine covering the grid by overlapping cubes of side $k$, with an input one in every cube. An empty box in a typical fair input forces $k=\Omega((\log n)^{1/d})$. For the precise version in Appendix~\ref{sec:plain}, a coarse path coloring forces a further factor $\log^* n$ in the radius. To reach the sharp endpoint we let each cube carry a rank in $\{0,\ldots,k-1\}$. It can point to a nearby cube of smaller rank. Only cubes of rank zero need a witness. Local comparisons synchronize the side lengths, even though the side length itself is absent from the alphabet.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.36cm,y=0.36cm,font=\small,>=stealth]
\foreach \i/\h in {0/3,1/2,2/1,3/0} {
 \begin{scope}[xshift=\i*3.3cm]
 \draw[thick] (0,0) rectangle (5,5);
 \foreach \u in {1,2,3,4} \draw[black!25] (\u,0)--(\u,1);
 \draw[black!25] (0,1)--(5,1);
 \fill[gridteal] (\h+.5,.5) circle (3pt);
 \node[below] at (2.5,-.15) {rank $\h$};
 \end{scope}
}
\foreach \i in {0,1,2} \draw[->,thick,gridteal] (\i*9.1667+5.4,2.8)--(\i*9.1667+8.8,2.8);
\node at (3*9.1667+3.4,3.2) {$1$};
\end{tikzpicture}
\caption{A chain of cores with side $k=5$, drawn apart although they may overlap. The marker in the lowest row encodes the rank. Each positive-rank core points to one of smaller rank. In the endpoint example the rank-zero core contains an input one.}
\label{fig:chain}
\end{figure}

A witness now serves a region of radius of order $k^2$. Placing the cubes costs $O(k(1+\log^*k))$ and following the pointers costs $O(k^2)$. The latter cost absorbs the former. Two dimensions let us compare lengths and ranks by moving signals diagonally. The construction also admits infinite components as local limits. An alternating bit on every component rules them out on odd tori and in measurable solutions driven by iid data.

\paragraph{From witnesses to exponents.}
For a run of $2d\log_2 k+O(1)$ ones, the expected number of starts within reach is of order
\[
        k^{2d}p^{2d\log_2 k}=k^{2d\log_2(2p)} .
\]
For our consecutive-word tests, the logarithm of the probability of finding no start has magnitude comparable to this expectation. Establishing this requires controlling overlapping starts. Arbitrarily clustered patterns need not obey such an estimate.

\paragraph{Why choosing the scale after seeing the input does not help.}
A region without witnesses at a given scale need not preclude success at a different scale. Instead of looking for an input that defeats all choices, we run the proposed rule on an odd torus of side proportional to its radius. In every valid output two widely separated sites can recover the same scale from disjoint views. If the observations agree with probability $1-\delta$, one value has probability at least $1-\delta$. We can therefore test just one scale. A block containing a failure on the auxiliary torus can be copied into many independent trials on the original torus. This last step is what makes the bounds uniform close to the transition.

\paragraph{Exact exponents and computability.}
For a polynomial radius constants matter. Suppose that at scale $k$ a witness starts at a given site with probability $(L+o(1))\log_2k/k^{2d}$. In each coordinate a pointer moves by between $-k$ and $2k-1$, so a chain of $k-1$ pointers reaches a box of volume $(3^d+o(1))k^{2d}$. Our routing rule searches essentially all of this box. It fails with probability $k^{-A+o(1)}$, where $A=3^dL/\log2$, and a failure in a region of volume $k^{2d}$ costs a single violated constraint. Since $r=k^{2+o(1)}$, the error per site is $r^{-d-A/2+o(1)}$, and the exponent is $1/(d+A/2)$. To tune $L$ without knowing the input law we select witnesses by their symbol counts, because words with equal counts are equally likely under every iid law. The cubes have room to simulate a Turing machine that makes this selection with better and better approximations to $L$. Conversely, a finite search determines the optimal radius on a given torus up to a constant change of the side. So only limits of computable sequences can occur.

\paragraph{Organization.}
Section~\ref{sec:gap} proves the general gap. Sections~\ref{sec:profile} and~\ref{sec:powers} give the probability estimates and derive the complexity bounds. Section~\ref{sec:cubes} constructs the finite verifier and the local algorithm used there. Section~\ref{sec:q18} treats polynomial radii. The appendices give the speedups, the infinite-grid arguments, the matching placement lower bound and finite checks.

\subsection{Related work}\label{sec:related}
Naor and Stockmeyer \cite{ns} introduced locally checkable labeling problems. Chang, Kopelowitz and Pettie \cite{ckp} and Chang and Pettie \cite{cp} developed gap and hierarchy theorems in the LOCAL model. The two-dimensional grid speedup is due to Brandt, Hirvonen, Korhonen, Lempi\"ainen, \"Osterg{\aa}rd, Purcell, Rybicki, Suomela and Uzna\'nski \cite{bhk}. Grunau, Rozho\v n and Brandt \cite{grb} settled the lower end of the spectrum on oriented grids. Greb\'ik and Rozho\v n \cite[Theorem~2.3]{gr} state the classification with inputs in all dimensions. Appendix~\ref{sec:cells} spells out its pointwise worst-case gap for our success convention.

On bounded-degree graphs, Balliu, Hirvonen, Korhonen, Lempi\"ainen, Olivetti and Suomela \cite{newclasses} realized deterministic worst-case complexities $\Theta((\log n)^\alpha)$ for rational $\alpha\ge1$ and $2^{\Theta((\log n)^\theta)}$ for rational $0<\theta\le1$. Their construction programs complexity through the graph structure. Here the graph family is fixed throughout, exponents strictly between $1/d$ and $1$ occur, and Theorem~\ref{thm:spectrum} varies only the input law.

Allenberg-Navony, Itai and Moran \cite{aim} studied average communication costs on distributed inputs. Node-averaged complexity \cite{bbkos} averages over sites, and shared randomness \cite{shared} supplies common random bits. We require simultaneous correctness, with independent private marks. In contrast to longest-run questions such as carry propagation \cite{pip}, a single long run cannot certify coverage. The relevant failure is a large region without a suitable start. The path classification in \cite{grpath} uses a guarantee for every input. The companion paper \cite{path} treats feasible nearest-neighbor constraints on paths with stationary irreducible finite hidden Markov inputs, free endpoints and success $1-1/n$.

The derandomization in Section~\ref{sec:gap} uses established local lemma techniques \cite{cp,ghk,cgmpt,bern,by}. In particular, the box construction and conditional expectations are close to the proof of \cite[Theorem~3.4]{gr}. That theorem improves a sufficiently fast coding-radius tail of an exact rule uniformly over inputs. Here we start with an inexact rule under a specified input law. The conditional infinite-grid criterion also follows from the Borel local lemma \cite{by}. The quantitative separation comes from the random-input examples. For a different threshold in dimension $d\ge2$ see the companion paper \cite{fin}. Under iid input, fixed finite multiplicity, separation in every $\Lambda_w$ and finite mean reading radius, that paper obtains a $1/r$ obstruction. Its reading radius at $v$ is the least $s$ such that every labeling legal throughout $\Lambda_s(v)$ agrees on $\Lambda_{w+1}(v)$ with a global solution.

Berlow, Bernshteyn, Lyons and Weilacher \cite[Definition~3.14 and Section~4]{bblw} use rectangles, colorings and diagonal signals to separate classes of exact solutions. We use related geometric tests to enforce a common variable side and strict descent between overlapping cubes. Turing machines and computability also govern the numerical invariants of tilings. Hochman and Meyerovitch \cite{hm} showed that the entropies of shifts of finite type in dimension at least two are exactly the nonnegative numbers that are limits from above of computable sequences of rationals. Meyerovitch \cite{mey} described the possible entropy dimensions by arithmetical classes of real numbers. In Theorem~\ref{thm:q18} such a class appears for the radius of local algorithms on random inputs.

The sliding-window obstruction used for the plain task is due to Holroyd, Schramm and Wilson \cite[Proposition~5]{hsw}.

\section{From one random torus to all inputs}\label{sec:gap}
We separate the probabilistic step from a standard deterministic one. For a fixed input, let a bad event at $v$ depend on the input and on independent finite-valued random variables in $\Lambda_\rho(v)$, by the same prescription at all sites. Proposition~\ref{prop:lll} in Appendix~\ref{sec:cells} shows that if each event has probability at most $\eps_d(\rho+1)^{-d}$, one can fix all variables to avoid all events using locally distinct identifiers in $[H]$ and radius $O_{d,\rho}(1+\log^*H)$. We include the proof since the exponent $d$ and the dependence on $\rho$ matter here.

\begin{proof}[Proof of Theorem~\ref{thm:torus}, the dichotomy]
Let $\alpha$ be the least probability of an input symbol, and let $c>0$ be a small constant that depends on $\alpha$, $d$ and $w$. If (b) fails for this $c$, there are arbitrarily large $n_*=N_*^d$ for which some rule $f$ of radius $r\le c(\log n_*)^{1/d}$ solves the task on a random input on $\mathbb T_{N_*}$ with probability at least $1/2$. We fix one such $n_*$, large enough for the estimates below, and show that (a) holds. Put $D=2(r+w)+1$. If $c$ is small enough and $n_*$ is large, then
\begin{equation}\label{eq:small}
 2D\le N_*,\qquad \alpha^{-D^d}\le n_*^{1/2},\qquad 2\,(2D)^{2d}\le \varepsilon_d\,n_*^{1/2}.
\end{equation}

\emph{The error is small for every pattern.} The view of a constraint has side $D\le N_*$. So a given constraint fails with the same probability $p$ as on $\Z^d$. The torus contains $\lfloor N_*/D\rfloor^d\ge n_*/(2D)^d$ disjoint cubes of side $D$, and the constraints at their centers fail independently. Hence
\[
 \tfrac12\le(1-p)^{n_*/(2D)^d}\le\exp\bigl(-pn_*/(2D)^d\bigr),\qquad\text{so}\qquad p\le\frac{(2D)^d}{n_*}.
\]
Each pattern of input symbols on the view has probability at least $\alpha^{D^d}$. Given any such pattern, the constraint therefore fails with conditional probability at most
\[
 \alpha^{-D^d}\,\frac{(2D)^d}{n_*}\ \le\ \frac{(2D)^d}{n_*^{1/2}}\ \le\ \frac{\varepsilon_d}{2\,(2D)^d}\ \le\ \frac{\varepsilon_d}{2\,(r+w+1)^d},
\]
by \eqref{eq:small}.

\emph{All inputs on all large tori.} From now on $r$ and $f$ (including the size parameter $n_*$) are fixed, and we consider any large $N$ and $n=N^d$. Since $f$ is measurable, for each of the finitely many input patterns on $\Lambda_r$ it is approximated in probability by functions of the first $\ell$ bits of each mark. Use one precision for all patterns by taking the maximum of their individual precisions. A constraint reads $(2w+1)^d$ labels. So by a union bound we may replace $f$ by a rule $f'$ that reads only $\ell$ bits of each mark, for some fixed $\ell$, and fails with conditional probability at most $\varepsilon_d(r+w+1)^{-d}$ given any pattern.

Let $\sigma_v$ be uniform in $\{0,1\}^\ell$, and let $B_v$ be the event that the constraint at $v$ fails when $f'$ is run on the input $x$ and the strings $\sigma$. Proposition~\ref{prop:lll} applies with $\rho=r+w$ for every input $x$. Give each site an identifier in $[n^3]$, read from its mark. Some two sites share an identifier with probability at most $n^2\cdot n^{-3}=1/n$. Otherwise the proposition finds strings for which no constraint fails, in radius $O(\log^*n)$. Running $f'$ on them adds the constant $r$. This proves (a). The alternatives are disjoint since $\log^* n=o((\log n)^{1/d})$.
\end{proof}

The same estimate, combined with a Ramsey argument, shows that even along a subsequence one cannot have radius $o(\log^* n)$ unless a deterministic bounded-radius rule works on every input (Appendix~\ref{sec:cells}). On the infinite grid the conditional bound implies an exact equivariant solution (Appendix~\ref{sec:infinite}).

\section{How witness probabilities control the radius}\label{sec:profile}
Throughout this section $d\ge2$. We give a single estimate for all the examples, including the endpoint. This separates the probability argument from the local implementation.

\subsection{The family of tasks}
Fix $b\ge1$ and a nonempty $W\subseteq\{0,1\}^b$ with $0^b\notin W$. A \emph{witness} at $y$ consists of $m(k)$ consecutive words in $W$, starting at $y$ and read in direction $e_1$. Here $k$ is a positive integer chosen by the output. Write $u=u(p)$ for the probability that $b$ iid Bernoulli$(p)$ bits form a word in $W$. A specified start has probability $u^{m(k)}$.

We require $1\le b\,m(k)\le k$ for $k\ge k_0$. We use the following three choices, taking $k_0$ large enough. All integer parameters are fixed, $A,B\ge1$, $L\ge0$, and $\ell_B(x)=1+\lfloor\log_{2^B}x\rfloor$.
\begin{align}
 & m(k)=1,\quad b=1,\quad W=\{1\},\quad k_0=1, \label{eq:single}\\
 & m(k)=L+A\ell_B(k), \label{eq:words}\\
 & m(k)=t(k)-L-A\ell_B(t(k)),\quad t(k)=2d\ell_1(k),\quad b=1,\quad W=\{1\}. \label{eq:runs}
\end{align}
In~\eqref{eq:runs} also require $t(k)\le k$ above the cutoff. The length need not be monotone. In each case the parameters define one verifier for all input laws and sizes.

Here are the properties of the construction we need. A \emph{gap} in a set of centers at scale $R$ means a site with no center at distance at most $2R$.
\begin{lemma}[Ranked cubes]\label{lem:interface}
For each choice above there is a total range-one task with two modes. Every valid labeling has the same mode everywhere.
\begin{enumerate}
\item On an odd torus of side $M$, a valid first mode has a common integer $k_0\le k<M/5$. Each site lies in a core of side $k$ in one of a fixed number of layers. From any site one can read $k$ from output labels within distance $\lfloor M/5\rfloor$. Every $\Lambda_{2k^2}(v)$ contains a witness start.
\item The second mode requires a three-coloring proper along $e_1$ and constant along $e_2$.
\item For each sufficiently large power of two $R$, put $k=6R+1$. There is a first-mode rule on $\Z^d$ of radius at most $C_0R^2$ using centers determined by marks alone. Each site is a gap with probability at most $e^{-c_0R^{2d}}$. Failure at $v$ implies either a gap in $\Lambda_{R^2+3R}(v)$ or the absence of witness starts in $\Lambda_{R^2}(z)$ for some $z\in\Lambda_{3R}(v)$. These properties also hold on tori with $N\ge 4C_0R^2$.
\end{enumerate}
For $0<p<1$ there is no exact solution on $\Z^d$, although every input admits a valid labeling.
\end{lemma}

Section~\ref{sec:cubes} proves the lemma. The key geometry is a cover with cores of side $k$ inside cubes of side $5k$. Each step of a descending chain traverses $O(k)$ sites and there are at most $k$ cubes in the chain. Conversely a dense enough net routes to any witness within a small constant times $k^2$.

\subsection{Two independent observations force one scale}
\begin{lemma}[Agreement]\label{lem:agree}
Let two iid random variables with finite range agree on an event $S$ of probability $1-\delta$. There is a value $a$ for which $S$ and both variables taking value $a$ have joint probability at least $1-2\delta$.
\end{lemma}
\begin{proof}
If the probabilities are $p_i$, then $1-\delta\le\sum_i p_i^2\le\max_i p_i$. Take a maximizing value and discard the outcomes outside $S$.
\end{proof}

Fix a radius $r\ge0$ and put
\[
 t=2r+3,\qquad M=25t.
\]
Run the rule on $\T_M$ with its original size parameter frozen. Let $S$ be global success on this auxiliary torus. The same local function is available whenever the original view fits without identifications.

\begin{lemma}[Selection of a scale]\label{lem:select}
If $\PP(S)=1-\delta$ with $\delta<1/4$, some fixed $k_0\le k<5t$ satisfies
\[
  \PP(S\text{ in mode one with side parameter }k)\ge1-2\delta .
\]
\end{lemma}
\begin{proof}
At $0$ and $\lfloor M/2\rfloor e_1$, read the scale as in Lemma~\ref{lem:interface}. Read a special symbol in mode two, and use a fixed default on malformed patches. Each observation uses inputs and marks within $5t+r$. Since $2(5t+r)<\lfloor M/2\rfloor$, the observations are iid. They agree on $S$.

To rule out the special symbol, assign a common default color at sites in mode one. At $v_j=jt e_2$, $1\le j\le4$, the pairs $(c_{v_j},c_{v_j+e_1})$ are iid. The two coordinates have equal marginal laws by translation invariance. Every off-diagonal atom $(a,b)$ has probability at most $\min\{\PP(c=a),\PP(c=b)\}\le1/2$. Successful mode two requires four copies of one off-diagonal atom, an event of probability at most $2^{-3}$ after summing over atoms. Apply Lemma~\ref{lem:agree}. Since $1-2\delta>1/2$, its selected value must be a finite scale.
\end{proof}

The selected scale depends on the rule and the law. It is fixed \emph{before} testing the input for a region without witnesses. The argument neither conditions the input on a particular output nor takes a union bound over possible scales.

\subsection{The cost of a region without starts}
\begin{lemma}\label{lem:holes}
Fix $b,W$ and a compact bias interval $I\subset(0,1)$. There are constants $c,C>0$ uniform over $p\in I$ and all lengths $m\ge1$.
\begin{enumerate}
\item For any finite set $Q$ of starting sites on $\Z^d$, or on $\T_M$ with $bm<M/2$,
\[
 \PP(\text{no witness of length $m$ starts in } Q)\ge \exp(-C |Q|u^m).
\]
\item If $Q$ is a box of side $l\ge b$ in $\Z^d$, or lifts to such a box together with the required preceding and following words on a torus, this probability is at most $\exp(-c |Q|u^m)$.
\end{enumerate}
Here length counts words.
\end{lemma}
\begin{proof}
For the lower bound let $F_y$ denote the occurrence at $y$, of probability $q_m=u^m$. The event overlaps at most $2bm-2$ others, all on its row. Uniformly for sufficiently large $m$ we have $2q_m\le1/2$ and $(2bm-2)2q_m\le1/2$, since $\sup_I u<1$. Given avoidance of any subset of the other events, the conditional probability of $F_y$ is at most $2q_m$. Indeed, induct on the number of events avoided. Conditioning only on avoidance of nonneighbors leaves the probability equal to $q_m$. If neighbors remain, the induction hypothesis and a union bound give conditional probability at least $1/2$ of avoiding them all. The all-zero assignment guarantees positive denominators. Multiplying the avoidance probabilities gives at least $(1-2q_m)^{|Q|}\ge e^{-4|Q|q_m}$. For the finitely many smaller $m$, set the at most $bm|Q|$ involved bits to zero and use $\inf_I u>0$ and $\sup I<1$.

For the upper bound, use a most frequent residue class modulo $b$ in each row, leaving at least $|Q|/b$ starts. At each retained start ask for a word outside $W$ immediately before $m$ words in $W$. This event has probability $v=(1-u)u^m$. Overlapping such events exclude one another. For a current event $F$, let $G$ denote avoidance of the preceding disjoint events and $G'$ avoidance of the preceding overlapping ones. Then $F\subseteq G'$ and $F$ is independent of $G$. Hence
\[
 \PP(F\mid G\cap G')=\frac{\PP(F)\PP(G)}{\PP(G\cap G')}\ge v .
\]
The chance of avoiding all these events is at most $(1-v)^{|Q|/b}$. This proves the bound without sacrificing a factor $m$ to disjoint windows.
\end{proof}

\subsection{A bound for every radius}
For $t=2r+3$ put
\begin{equation}\label{eq:profile}
 H(r)=\max_{k_0\le k<5t}\min\{k^{2d},t^d\}\,u^{m(k)},\qquad
 F(k)=k^{2d}u^{m(k)} .
\end{equation}
An empty maximum is zero. The truncation at $t^d$ reflects the volume of the auxiliary torus. It prevents a large value of $k$ from counting the same start many times.

\begin{theorem}[Bounds from witness counts]\label{thm:transfer}
Consider the tasks of Lemma~\ref{lem:interface}. Write $P_N(f)$ for global success of $f$. Uniformly for $p$ in a fixed compact subinterval of $(0,1)$ the following bounds hold.
\begin{enumerate}
\item Every radius-$r$ rule satisfies, for $N\ge4r+5$,
\begin{align}
 P_N(f)&\le\exp\left[-c\left(\frac{N}{t}\right)^d e^{-C H(r)}\right], \label{eq:block}\\
 D_r&\ge c\,t^{-d}e^{-C H(r)} . \label{eq:Din}
\end{align}
\item For $R$ a sufficiently large power of two and $k=6R+1$, a rule $f_R$ of radius $C_0R^2$ satisfies
\begin{align}
 1-P_N(f_R)&\le C\left(\frac{N}{R^2}\right)^d e^{-c F(k)}
       \qquad(N\ge4C_0 R^2), \label{eq:globalupper}\\
 D_{\lceil C_0R^2\rceil}&\le C e^{-c F(k)} . \label{eq:Dout}
\end{align}
\end{enumerate}
The constants can be chosen independently of the length function and cutoff once $d,b,W$ and the bias interval are fixed. The lower threshold for $R$ may depend on the cutoff. Take $C_0$ to be an integer, increasing it if needed.
\end{theorem}

\begin{proof}
\emph{Lower bounds.} On the auxiliary torus, if $\delta<1/4$, choose $k$ by Lemma~\ref{lem:select}. On its successful event there must be a start in $Q=\Lambda_{2k^2}$. Here $bm(k)\le k<M/5$ and $|Q|\le C_d\min\{k^{2d},t^d\}$. By Lemma~\ref{lem:holes},
\[
 2\delta\ge\PP(\text{no start of length $m(k)$ in }Q)\ge e^{-CH(r)}.
\]
Thus $\delta\ge c e^{-CH(r)}$ also when $\delta\ge1/4$. Translation invariance gives the per-site bound $\delta/M^d$ on $\T_M$. The view of a constraint has side $t$, so its failure probability on $\Z^d$ is identical. This proves~\eqref{eq:Din}.

For the finite bound keep a whole block. Partition $\T_M$ into $25^d$ boxes of side $t$. Each contains a violation with probability at least $\delta/25^d$. Its complete view has side $t+2(r+1)=4r+5<M$. The event therefore has the same probability on $\T_N$. At least $\lfloor N/(4r+5)\rfloor^d$ such views fit disjointly there. They use independent inputs and marks, proving~\eqref{eq:block}. Using just the per-site lower bound here would lose a factor of order $r^d$.

\emph{Upper bounds.} On $\Z^d$, for $R$ large, every $\Lambda_{R^2}(z)$ with $z\in\Lambda_{3R}(v)$ contains $\Lambda_{\lfloor R^2/2\rfloor}(v)$. Lemmas~\ref{lem:interface} and~\ref{lem:holes} bound the error at $v$ by
\[
 C R^{2d}e^{-c_0R^{2d}}+\exp(-cR^{2d}u^{m(k)}).
\]
This implies~\eqref{eq:Dout} since $F(k)\le C_d R^{2d}$.

On the torus take a deterministic mesh with at most $C_d(N/R^2)^d$ sites and covering radius $\lfloor R^2/2\rfloor$, by taking products of equally spaced points with a possibly shorter last step. This mesh is only for the probability estimate. If every mesh box of radius $\lfloor R^2/2\rfloor$ has a start, every box of radius $R^2$ does. The word tests fit since $bm(k)\le k$ and $C_0$ may be enlarged. A union bound over the mesh gives the second term below. The first term pays for all possible gaps in the net.
\[
  1-P_N(f_R)\le N^d e^{-c_0R^{2d}}
           +C_d(N/R^2)^d e^{-cF(k)}.
\]
Factor out $(N/R^2)^d$ and absorb $R^{2d}$ into the first exponential.
\end{proof}

\paragraph{Worst-case complexity.}
For the zero input there are no witnesses. On $\T_M$ successful mode one is impossible. The mode-two estimate in Lemma~\ref{lem:select} applies unchanged, so $\delta\ge7/8$. The same block argument with constant input and independent marks gives $P_N(f)\le e^{-c(N/t)^d}$ whenever $N\ge4r+5$. This forces worst-case radius $\Omega(N)$ for every task in the family. Mode two yields the matching upper bound.

\section{The complexity spectrum}\label{sec:powers}
\subsection{The endpoint and the uniform law}

\begin{proof}[Sharpness in Theorems~\ref{thm:torus} and~\ref{thm:threshold}]
In~\eqref{eq:single}, with fair bits, $F(k)=k^{2d}/2$ and $H(r)=O((1+r)^d)$. Taking $R^2$ comparable to a sufficiently large multiple of $(\log n)^{1/d}$ in~\eqref{eq:globalupper} gives failure at most $1/n$. The zero-input lower bound excludes alternative (a) of Theorem~\ref{thm:torus}. For the error on $\Z^d$ take the largest dyadic $R$ with $\lceil C_0R^2\rceil\le r$, so $R^2\asymp r$. Equations~\eqref{eq:Din} and~\eqref{eq:Dout} give $D_r=\exp(-\Theta(r^d))$. Lemma~\ref{lem:interface} excludes an exact solution.
\end{proof}

\begin{theorem}[Consecutive words]\label{thm:words}
For~\eqref{eq:words} let
\[
 \beta=d-\frac{A}{2B}\log_2(1/u),\qquad \beta_+=\max\{0,\beta\}.
\]
For any fixed permissible $L,k_0$ and $s=1+\rad_n(p)$,
\begin{equation}\label{eq:general}
          1+\log(N/s)\asymp s^{\beta_+}
\end{equation}
uniformly on compact bias intervals in $(0,1)$. For fixed $p$ the radius is $\Theta(N)$ if $\beta\le0$. If $\beta>0$ it is $\Theta((\log n)^{1/\beta})$, the upper bound holds at success $1-1/n$, and $D_r=\exp(-\Theta(r^\beta))$.
\end{theorem}
\begin{proof}
On the given interval $u$ stays bounded away from zero and one. Uniformly,
\[
 u^{m(k)}\asymp k^{-2(d-\beta)},\qquad F(k)\asymp k^{2\beta},\qquad H(r)\le C t^{\beta_+}.
\]
For the last estimate split at $k=\sqrt t$. Below this point use $k^{2\beta}$. Above it use $t^dk^{-2(d-\beta)}\le t^\beta$.

For any radius $r\le N/10$ and large $N$, \eqref{eq:block} gives
\begin{equation}\label{eq:loweruniform}
 P_N(f)\le \exp\left[-c\left(\frac{N}{1+r}\right)^d
                             \exp(-C(1+r)^{\beta_+})\right].
\end{equation}
At $r=\rad_n$ this implies $1+\log(N/s)\le C' s^{\beta_+}$. The same conclusion is immediate for $\rad_n>N/10$. The argument applies to any successful rule, so no maximizer of success probability is needed. It also shows $\rad_n\to\infty$ uniformly.

For the reverse inequality it suffices to consider $\beta>0$. Take the largest dyadic $R$ with $C_0 R^2\le\rad_n/4$. Then $R^2\asymp s$, $4C_0R^2\le N$ and the rule from~\eqref{eq:globalupper} has radius strictly below the optimum. Thus
\[
  1/2 < 1-P_N(f_R)\le C(N/s)^d\exp(-c s^\beta).
\]
The constants are uniform since $0<\beta\le d$. Taking logarithms gives the other direction of~\eqref{eq:general}.

For fixed positive $\beta$, first $s^\beta=O(\log N)$ and then $\log(N/s)\sim\log N$. This proves the radius estimate. Taking $R^2$ comparable to a sufficiently large multiple of $(\log n)^{1/\beta}$ gives the high-success bound. Equations~\eqref{eq:Din} and~\eqref{eq:Dout} give the two error estimates, absorbing $t^{-d}$ for fixed $\beta>0$. When $\beta\le0$, \eqref{eq:general} gives $s=\Theta(N)$ directly.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:spectrum} and~\ref{thm:fair}(1)]
Take $W=\{1\}$, $b=B=1$, $A=2d$ and $L=0$. Then $u=p$ and $\beta=d\log_2(2p)$. Finally, on fair bits with $W=\{1\}$ choose positive integers $A,B$ with $A/B=2(d-1/\alpha)$. Then $\beta=1/\alpha$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:crossover}]
Put $y=\log(N/s)$ and $\beta=\beta_+(p_n)$. Equation~\eqref{eq:uniform} gives $1+y\asymp\exp(\beta(\log N-y))$. Bounded $\beta\log N$ forces bounded $y$ and conversely, also along subsequences. This gives the two equivalences. For the specified $p_n$ take a subsequence on which $\log s/\log N\to x$. The right side of~\eqref{eq:uniform} is $(\log n)^{zx+o(1)}$. The left side is $O(\log n)$, and is $\Theta(\log n)$ if $x<1$. Hence $zx\le1$, with equality if $x<1$. This determines $x$ uniquely.

For $z<1$, first $1+y=O(N^\beta)=O((\log n)^z)$, so $\beta y=o(1)$. Substitution gives $y=\Theta((\log n)^z)$.

For this law with $0<z<1$, every $r\le N/10$ satisfies $(1+r)^{\beta_+}\le N^\beta=(\log n)^z$. By~\eqref{eq:loweruniform} failure is at least $c'\exp(-C'(\log n)^z)>1/n$ for large $n$. Totality supplies the upper bound. \end{proof}

\paragraph{Other success probabilities.}
The same estimates give a bound uniform in the allowed global failure probability $0<\delta\le1/2$. For the task of Theorem~\ref{thm:words}, write $s_\delta$ for one plus the least radius achieving success $1-\delta$. Then
\[
 s_\delta^{\beta_+}\asymp
 \min\big\{N^{\beta_+},\,1+\log(N/s_\delta)+\log(1/\delta)\big\}.
\]
Indeed, for $s_\delta-1\le N/10$ use $-\log(1-\delta)\le2\delta$ in~\eqref{eq:loweruniform} to bound the second term of the minimum by $O(s_\delta^{\beta_+})$. For larger radii use the first term. Conversely $s_\delta\le N$, and for $\beta>0$ the upper-bound rule at radius at most $(s_\delta-1)/4$ has failure greater than $\delta$, giving the other comparison by~\eqref{eq:globalupper}. For $\beta\le0$ both sides are one. These constants are uniform over the same compact intervals as in Theorem~\ref{thm:words}.

\subsection{Between polylogarithmic and polynomial radius}\label{sec:intermediate}
\begin{proof}[Proof of Theorem~\ref{thm:fair}(2)]
Write $a=1/\theta=A/B\ge1$ in lowest terms. Use~\eqref{eq:runs}, with $L$ chosen below. For all $k\ge k_0$, uniformly in $L$,
\[
 2^{-m(k)}\asymp 2^L k^{-2d}(\log k)^a,\qquad
 F(k)\asymp 2^L(\log k)^a,\qquad H(r)\le C 2^L(\log(2+r))^a.
\]
Indeed $2^{-t(k)}\asymp k^{-2d}$ and $2^{A\ell_B(t(k))}\asymp t(k)^a$. The upper bound for $H$ uses only $k<5t$. No comparison between the lengths at consecutive scales is necessary.

Take the least $L\ge0$ with $2^L\ge C_1\gamma^{-a}$, for a sufficiently large constant $C_1=C_1(d,\theta)$. Choose $k_0$ afterwards. For the largest dyadic $R$ with $C_0R^2\le\exp(\gamma(\log n)^\theta)$ we have $\log R\ge(\gamma/3)(\log n)^\theta$ for large $n$. The view fits since $\gamma<1/d$. By~\eqref{eq:globalupper} failure is at most
\[
       C n\exp\big(-c 2^L(\gamma/3)^a\log n\big)\le1/n.
\]
For the lower bound let $r=\lfloor\exp(\eta\gamma(\log n)^\theta)\rfloor$. Since $2^L\le 2 C_1\gamma^{-a}$, choosing $\eta>0$ sufficiently small in terms of $d,\theta$ alone ensures $t^d\le n^{1/4}$ and $C H(r)\le(\log n)/4$ for the constant in~\eqref{eq:block}. Hence success is at most $\exp(-c n^{1/2})$. The integer optimum exceeds $r$, proving the claim with $c_{d,\theta}=\eta$.
\end{proof}

\begin{corollary}\label{cor:interror}
For the task just constructed, $D_r=\exp(-\Theta((\log r)^{1/\theta}))$.
\end{corollary}
\begin{proof}
Use~\eqref{eq:Din} and~\eqref{eq:Dout} with $R^2\asymp r$ and $\lceil C_0R^2\rceil\le r$. Since $a\ge1$, the factor $t^{-d}$ changes only the constant in the exponent.
\end{proof}

\subsection{Prescribing the dependence on the density}
A word set $W$ can be chosen by rounding the coefficients of a Bernstein polynomial. Related uses of word counts and integer coefficients appear in coin simulation and approximation theory \cite{hnp,gl}. Theorem~\ref{thm:words} turns the resulting probabilities into exponents.

\begin{theorem}\label{thm:prescribe}
Let $d\ge2$, let $I\subset(0,1)$ be a compact interval, let $f:I\to[0,d]$ be continuous and let $\varepsilon>0$. There is a total range-one task with one input bit and a continuous function $\gamma:I\to[0,d]$ with $\|\gamma-f\|_\infty<\varepsilon$ such that, for each fixed $p\in I$,
\[
 \mathcal R_n=\begin{cases}\Theta\bigl((\log n)^{1/\gamma(p)}\bigr)&\text{if }\gamma(p)>0,\\ \Theta(n^{1/d})&\text{if }\gamma(p)=0.\end{cases}
\]
\end{theorem}
\begin{proof}
Take $A=2d$ and $B=1$ in Theorem~\ref{thm:words}. Then $\beta=d\log_2(2u)$, so the claim holds with $\gamma=\phi(u(p))$, where $\phi(u)=\max\{0,d\log_2(2u)\}$ with $\phi(0)=0$, and $u(p)$ is the probability of the set $W$. Put $g(p)=2^{f(p)/d-1}$. This is a continuous function with values in $[\frac12,1]$ and $\phi(g(p))=f(p)$. Since $\phi$ is uniformly continuous on $[0,1]$, it is enough to find $b$ and $W$ such that $u$ is uniformly close to $g$ on $I$.

Extend $g$ to $[0,1]$ by its endpoint values. For a large $b$ and $0\le j\le b$ let $W$ contain as close as possible to $\binom bjg(j/b)$ of the words with $j$ ones. Then remove the zero word. The resulting set is nonempty for large $b$ since $g\ge1/2$. If $I\subset[a,1-a]$ with $a>0$, a single word has probability at most $(1-a)^b$ for $p\in I$. So
\[
 \Bigl|u(p)-\sum_{j=0}^b\binom bjp^j(1-p)^{b-j}g(j/b)\Bigr|\le(b+2)(1-a)^b .
\]
The sum is the Bernstein polynomial of $g$, which converges to $g$ uniformly as $b\to\infty$.
\end{proof}

For example, take $b=3$ and all six nonconstant words. Then $u=3p(1-p)$, and the radius is polylogarithmic exactly for $p_-<p<p_+$, where $p_\pm=(1\pm1/\sqrt3)/2$. At both boundary points and everywhere else in $(0,1)$ it is $\Theta(N)$.

\begin{corollary}\label{cor:switch}
For every $J\ge1$ there is a total task of this kind with exactly $J$ transitions between the two regimes. Their locations can be made arbitrarily close to any prescribed $J$ distinct points in $(0,1)$.
\end{corollary}
\begin{proof}
Divide $[0,1]$ at the prescribed points into $J+1$ intervals, assigning a shared endpoint to the interval on its right. Accept words whose proportion of ones belongs to an even-numbered interval, numbering from one. In particular $0^b$ is rejected. Choose two test biases, one just to either side of each division point, with the $J$ resulting neighborhoods disjoint. By the law of large numbers $u-1/2$ has opposite signs at each such pair for large $b$. For $\tau=p/(1-p)$,
\[
 (1+\tau)^b(u-1/2)=\tfrac12\sum_{j=0}^b \sigma_j\binom bj \tau^j ,
\]
where $\sigma_j$ is $1$ for acceptance at weight $j$ and $-1$ otherwise. For large $b$ every interval contains a grid point $j/b$, so the coefficients change sign exactly $J$ times. Descartes' rule bounds the number of positive roots with multiplicity by $J$. The roots already found are therefore simple and exhaust the transitions. Apply Theorem~\ref{thm:words} with $A=2d,B=1$.
\end{proof}

\section{The ranked cube task}\label{sec:cubes}
We now prove Lemma~\ref{lem:interface}. First we give the local geometry and ranks, then the witness tests, and finally the algorithm. In the geometric description we start with the single-bit test~\eqref{eq:single}. Fix $d\ge2$.

\subsection{Cubes of a common side}\label{sec:cube-rules}
We specify finite sets of symbols and local checks. In this subsection they describe a cover of the grid by cubes. The next one connects the cubes to the input. Write $[a,b)$ for the integers from $a$ through $b-1$. Fix a number $q=q(d)$ of layers, chosen in Lemma~\ref{lem:net}. Neither $k$ nor a site coordinate is part of the alphabet.

\paragraph{Components and parity.}
Each layer has an occupancy bit. On every elementary coordinate square, three occupied corners force the fourth. Within a layer, occupied nearest neighbors must have opposite values of an auxiliary bit. Give unused fields a default value.

Every nearest-neighbor occupied component is a product of integer intervals, possibly infinite. Indeed, along an occupied path one may interchange consecutive steps in different coordinate directions by filling in the fourth corner of a square. Grouping the steps by coordinate in any order shows that any two points of the component can be spliced coordinate by coordinate. Each projection is an interval by connectedness, which proves the assertion.

\paragraph{Outer cubes and cores.}
On each component store $d$ band labels in $\{0,1,2,3,4\}$. Label $i$ is constant in directions transverse to $e_i$. Along $e_i$ it increases by zero or one at each step, starts at zero at a lower boundary and ends at four at an upper boundary. A boundary means that the next site in the indicated direction is unoccupied in the layer. Thus a finite component is divided into $5^d$ rectangular cells.

In each cell require all side lengths to be equal. For each pair of directions $i<j$ use one bit in each two-dimensional slice. On the two lower edges put one at their common corner and zero elsewhere. At all other sites copy the bit from the predecessor at displacement $-e_i-e_j$. Require one at the upper opposite corner. This checks equality of the two lengths exactly. The lower and upper edges are recognized by a change of band or by a component boundary. Diagonal copying is internal to a cell, so components touching only diagonally cannot exchange signals.

For a finite component these comparisons imply that all bands in all directions have the same length $k\ge1$. Any two bands in different directions meet in a cell, and bands in the same direction can be compared through a second direction. The component is an \emph{outer cube} of side $5k$. Its \emph{core} is the cell with every band label equal to two. Call its lower corner $a$ the anchor. Its \emph{test region} is the union of the cells with all labels in $\{1,2,3\}$. In these coordinates the three regions are
\[
 a+[-2k,3k)^d,\qquad a+[0,k)^d,\qquad a+[-k,2k)^d
\]
for the outer cube, core and test region, respectively. Require each site to belong to at least one core over the layers.

\paragraph{Scans.}
We often have to add up local information over a box. To find out whether a core contains an input one, set within the core $p_0=X$ and impose
\[
 p_i(v)=p_{i-1}(v)\lor p_i(v-e_i),\qquad 1\le i\le d,
\]
using zero for the second term at a lower face perpendicular to $e_i$. In a finite core the recurrence computes successive prefix ORs, so $p_d$ at the upper corner is one precisely when the core contains an input one. The same construction with addition saturated at two tests whether a box contains at most one marked site.

\paragraph{Comparing two layers.}
Figure~\ref{fig:comparison} illustrates the size check. The following test is imposed for every ordered pair of distinct layers. Work in an outer cube $P$ of the first layer, with core side $k$. Mark the sites of its test region that are anchors of the second layer. Being an anchor is locally visible by the lower faces of the core. By the saturated sum on $P$ require at most one mark in $P$. If there is a mark $b$, we want the core starting there in the second layer to have side $k$. We give the local implementation of the last sentence in detail.

For each ordered pair use the directions $e_1,e_2$, called horizontal and vertical, in each slice of $P$ with the remaining coordinates fixed. Number the columns and rows temporarily from $0$ through $5k-1$ for the proof. The rules themselves use only neighboring symbols.
\begin{enumerate}
\item Flag the whole column and the whole row of a mark. For a column use a prefix OR upwards and copy its top value back down the column. Use the horizontal version for rows. Write $V$ for the column flag.
\item In the top band (vertical label four) the first row of a new bit copies $V$ from one column to the left. Each higher row copies this bit from the site one row lower and one column to the left. Use zero at the left boundary, even if another component touches diagonally. Copy the resulting top row down its columns as a flag $T$.
\item On the marked row start a horizontal signal at the mark and stop it just before the column flagged by $T$. Explicitly, the signal at a site is the OR of the mark and the signal to its left, AND the negation of $T$, starting with zero at the left boundary of $P$. On a finite row without a mark it is therefore zero. Require membership in the second layer's core wherever this signal is one. At the intersection of a flagged row with $T$, require absence from the second layer's core.
\end{enumerate}
If the mark is in column $x$, the top band performs exactly $k$ right shifts. Since $k\le x<4k$, the column $x+k$ is still in $P$. Thus on the marked row the second layer must be in its core at $b,b+e_1,\ldots,b+(k-1)e_1$ and out at $b+ke_1$. Consecutive occupied sites in one layer belong to the same component. Hence the check forces exactly the claimed side length whenever both components are finite. With no mark all the flags can be zero.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.85cm,y=0.85cm,font=\small\sffamily,>=stealth]
\definecolor{tileblue}{HTML}{143851}
\definecolor{tilegreen}{HTML}{007369}
\definecolor{tileorange}{HTML}{B14B1A}
\begin{scope}
\fill[tilegreen!12] (1,1) rectangle (4,4);
\fill[tilegreen!70] (2,2) rectangle (3,3);
\foreach \u in {1,2,3,4} {
\draw[tileblue!45,thin] (\u,0)--(\u,5);
\draw[tileblue!45,thin] (0,\u)--(5,\u);
}
\draw[tileblue,thick] (0,0) rectangle (5,5);
\draw[tilegreen,thick] (1,1) rectangle (4,4);
\node[tilegreen] at (2.5,3.53) {Test region};
\node[white,font=\scriptsize\sffamily\bfseries] at (2.5,2.5) {Core};
\fill[tileblue] (2,2) circle (2pt);
\node[tileblue,below left,inner sep=2pt] at (2,2) {$a$};
\draw[tileblue,<->] (0,-.25)--node[fill=white,inner sep=1pt] {$5k$} (5,-.25);
\node[above,tileblue,font=\small\sffamily\bfseries] at (2.5,5.12) {One layer};
\end{scope}
\begin{scope}[xshift=6.6cm]
\fill[tileblue!9] (0,4) rectangle (5,5);
\draw[tileblue,thick] (0,0) rectangle (5,5);
\draw[tileblue!55] (0,4)--(5,4);
\node[right,tileblue,font=\scriptsize\sffamily] at (.04,4.5) {Top band};
\fill[tileorange!13] (1.65,1.65) rectangle (2.65,2.65);
\draw[tileorange] (1.65,1.65) rectangle (2.65,2.65);
\draw[tileorange,very thick,->] (1.65,1.65) -- (1.65,4);
\draw[tileorange,very thick,->] (1.65,4) -- (2.65,5);
\draw[tileblue,thick,dashed,->] (2.65,5) -- (2.65,1.65);
\draw[tilegreen,very thick,->] (1.65,1.65) -- (2.65,1.65);
\fill[tileorange] (1.65,1.65) circle (2.2pt);
\node[left,tileorange] at (1.65,1.65) {$b$};
\node[right,tileblue] at (2.65,1.65) {$b+ke_1$};
\node[right,tileblue] at (2.65,3.46) {$T$};
\draw[tileblue,<->] (1.65,1.29) -- node[fill=white,inner sep=1pt] {$k$} (2.65,1.29);
\node[above,tileblue,font=\small\sffamily\bfseries] at (2.5,5.12) {Testing a second layer};
\end{scope}
\end{tikzpicture}
\caption{A two-dimensional slice of an outer cube. A second core starts at $b$ in the test region. Its column flag goes up, moves one column right in each of the $k$ top rows, and returns as $T$. The marked row must leave that second core exactly at $T$.}
\label{fig:comparison}
\end{figure}

All these requirements are checks on a fixed finite list of bits and band labels. Prefix operations specify equations along neighboring sites. At a site $v$, check the equations for the bits at $v$ and the elementary squares based there. These checks read only $\Lambda_1(v)$, including the diagonal predecessors.

The checks are meant as local equations at every occupied site, and as nothing more. A predecessor outside the box over which a scan runs counts as zero. This box is the cell for the comparison of side lengths and the core for the test of the input. The anchor counts, the flags $V,T$, the rank flag $J$ below and the horizontal signals use the whole outer cube. These scans cross internal band boundaries. The value at the end of a scan is tested only at a site where the faces that end the scan are visible. For each ordered pair of layers the mark is a bit of its own. At every site it must be one exactly if the site lies in the test region of the first layer and is an anchor of the second. Statements such as that a scan computes a prefix OR, or that the horizontal signal vanishes on a row without a mark, are consequences for finite components. In infinite components the equations may have other solutions. No check asks for a component to be finite or to have a boundary. For finite components satisfying the geometric tests, the prescribed fields can be filled by the indicated scans.

\begin{lemma}\label{lem:scale}
In a labeling that satisfies these rules and has only finite occupied components, all cores have a common side length.
\end{lemma}
\begin{proof}
Suppose cores of sides $k\ge l$ with anchors $a,b$ meet or contain a nearest-neighbor pair between them. Distinct such cores belong to different layers, since within one layer touching sites lie in the same component and a component has one core. Coordinatewise $-l\le b_i-a_i\le k$, so $b\in a+[-k,2k)^d$. The comparison from the larger core forces $l=k$. The graph joining cores in this way is connected, since every site is covered and the lattice is connected.
\end{proof}

\subsection{Ranks and pointers}\label{sec:ranks}
So far nothing ties the cubes to the input. Each cube either certifies a witness or points to a cube of smaller rank. Ranks make sure that the pointers do not run in circles.

\paragraph{Ranks.}
For $i=1,2$ every occupied site whose label $i$ is two carries one of the letters $B$, $P$, $F$, for \emph{before}, \emph{pivot} and \emph{following}. This letter is constant in the directions transverse to $e_i$. Along $e_i$ only the successions $BB$, $BP$, $PF$, $FF$ are allowed inside the band, $F$ is forbidden at the lower end of the band and $B$ at its upper end. So in an outer cube the word along the band is $B^hPF^{k-1-h}$ with $0\le h<k$. On the diagonal of the core in the directions $e_1,e_2$, which is marked by the bits that check equality of lengths, the letters for $i=1$ and $i=2$ must be equal. Hence both words have the same $h$. We call $h$ the \emph{rank} of the cube.

\paragraph{Instructions.}
Every occupied component has an \emph{instruction}, which is equal at neighboring occupied sites. It is either the word \emph{stop} or the name of another layer. At the anchor it must be stop exactly if the letter for $e_1$ is $P$, that is, if the rank is zero. If it is stop, the core has to contain an input one. This is the test $p_d=1$ at the upper corner of the core. If it names a layer, there must be exactly one anchor of that layer in the test region. This is tested with the saturated sum at the upper corner of the outer cube.

\paragraph{Comparing ranks.}
Here is a second signal of the kind used for the sizes. In each slice start with the column flag $V$ in the lowest row of the outer cube and copy it upwards, each site from the site directly below. Only in the rows of vertical band two with the vertical letter $B$ copy instead from the site one row lower and one column to the left, with zero at the left boundary. Copy the resulting top row down its columns as a flag $J$. At the intersection of a flagged row with $J$, if the instruction names the second layer, require that the site is in the core of the second layer and has the letter $F$ for $e_1$ there.

\paragraph{The second mode.}
Finally there is a mode bit, which must be equal at neighboring sites. In mode one everything above is required. In mode two the only requirement is a color $c_v\in\{1,2,3\}$ with $c_v\ne c_{v+e_1}$ and $c_v=c_{v+e_2}$. This completes the single-bit version of the \emph{ranked cube task}. Mode two gives every input a valid labeling, on $\Z^d$ and on every torus of side at least three. For instance, properly color the first coordinate cycle with three colors and repeat along every other direction.

\begin{lemma}\label{lem:descent}
Suppose that in a valid labeling in mode one an outer cube of side $5k$ and rank $h>0$ points to a layer, and that the component of the anchor that it finds there is finite. Then that component is an outer cube of the same side whose rank is smaller than $h$.
\end{lemma}
\begin{proof}
The comparison of sizes gives the same side. Let $b$ be the anchor, in column $x$ of the first cube, so $k\le x<4k$. The new signal is shifted in exactly $h<k$ rows, so $J$ is the column $x+h$, which is still inside the cube. It meets the flagged row at $b+he_1$. This site is in the core with anchor $b$, and its letter there is $F$ exactly if $h$ is larger than the rank of the second cube.
\end{proof}
In a valid mode-one labeling with all components finite, at most $k-1$ pointer steps, each of sup-length less than $2k$ between anchors, lead to a stopping core. Allowing a further $k-1$ at both ends shows that every site is within $2k^2$ of a witness start. This uses only the stopping test, so the bound holds for all three versions.

\subsection{Certifying a witness with a finite alphabet}\label{sec:above}
For~\eqref{eq:words} and~\eqref{eq:runs}, replace the input OR requirement at a stop by the test below. Keep the ranks, instructions and second mode unchanged. Every auxiliary field uses a finite alphabet determined by the fixed parameters. Counters described on a slice are imposed in every slice, using only the indicated neighboring sites.

\emph{The side.} In the first band in direction $e_1$ a counter starts with one at the lower face, increases by one at each step until it reaches $k_0$, and must be $k_0$ at the end of the band.

\emph{Writing $k$ in base $2^B$ for~\eqref{eq:words}.} Work in each slice in directions $e_1,e_2$, and use only the first band in direction $e_1$. It has $k$ columns and $5k$ rows. Counted from below, the first $bL$ rows are called padding. The other rows are divided into consecutive groups of $bA$ rows, where the last group may be incomplete. A bounded counter that is constant along rows keeps track of this. In each column every group carries a digit in $\{0,\dots,2^B-1\}$ and a carry bit, which are copied within the group. Reading the groups from below, each column contains the number in the column to its left plus one, and the first column contains the number one. At the first row of a group this is the local equation
\[
 D+2^Bc_{\rm out}=D_{\rm left}+c_{\rm in},
\]
where $D_{\rm left}=0$ on the first column and $c_{\rm in}$ is the carry of the group below, or one for the lowest group. The highest group must have carry zero. So the last column of the band contains $k$, with the least significant digit at the bottom. Call a row \emph{marked} if it is padding, or if in this last column its group or a higher group has a nonzero digit. This is a scan from above in the last column, and the result is copied along the row. Since $k$ has $1+\lfloor\log_{2^B}k\rfloor$ digits, the marked rows are exactly the $b\,m(k)$ lowest rows. The inequality $b\,m(k)\le k$ ensures that all significant groups are complete. Any incomplete final group has digit and carry zero.

\emph{Subtracting a second digit count for~\eqref{eq:runs}.} In each slice in directions $e_1,e_2$ the preceding counter with $b=1$, no padding, groups of $2d$ rows and base two marks the lowest $t(k)$ rows. Let $I$ be the indicator of these rows. A second counter runs upwards and counts them. Counted from the left, the first $L$ columns of the outer cube are padding and the others are divided into groups of $A$ columns, where the last group may be incomplete. In each row every group carries a digit in base $2^B$ and a carry bit, which are copied within the group. At the first column of a group
\[
 D+2^Bc_{\rm out}=D_{\rm below}+c_{\rm in},
\]
where $D_{\rm below}$ is zero in the lowest row, and $c_{\rm in}$ is $I$ for the first group and the carry of the group to the left for the others. The last group must have carry zero. So the top row contains the number $t(k)$, with the least significant digit on the left. In this row mark the padding and all groups up to the highest one with a nonzero digit, by a scan from the right, and copy the marks down the columns. They are the first $h(k)$ columns. Finally mark the diagonal of the whole slice of the outer cube, with the rule of Section~\ref{sec:cube-rules} for squares, and use a bit $J$ that is constant along rows and equals the column mark on the diagonal. Then $J=1$ exactly in the lowest $h(k)$ rows. Here $h(k)=L+A\ell_B(t(k))$. Mark for shifting precisely the rows with $I=1$ and $J=0$, of which there are $m(k)$. The row bit and the rank flag are distinct fields. The assumptions $h(k)<t(k)\le k$ ensure that all significant groups are complete.

\emph{Stopping test.} Designations are allowed only in the core. A saturated count over the core, checked at its visible upper corner, must equal one for a stop and zero for a pointer. In each slice flag the entire column of a designation by a vertical OR and return scan. On the bottom row initialize the moving signal from this column flag, taking the flag one column to the left if this row is marked for a shift. On each higher row copy from directly below, or from below left for a shift. Use zero beyond the left face. Copy the final top row back down. For a designation at $v$ the resulting column contains $v+b\,m(k)e_1$, still inside the outer cube since $b\,m(k)\le k$.

On the designated row, start a signal at $v$ and stop it just before the shifted column, as in the comparison of sizes. A finite automaton, initialized with an empty word, reads consecutive input bits along the signal. It stores the partial word, checks membership in $W$ at each completion, and requires an empty partial word at the end. A site on the signal can see whether the next site is on it. Consequently the test at a finite stopping cube accepts exactly when some witness starts in its core. The witness may finish outside the core. A pointing cube needs no witness of its own.

\subsection{Reading the scale and excluding infinite components}
On $\T_M$ of odd side lift any valid first-mode labeling periodically to $\Z^d$. An infinite interval in a projection of a component would give an infinite occupied run and, by periodicity, a full coordinate line. Alternating parity is impossible on an odd cycle. Thus all components are finite. The same argument gives $5k<M$. Lemma~\ref{lem:scale} and the descent bound now imply the asserted common scale and coverage by witnesses.

At a given site take the least layer whose core contains it. Count consecutive core sites in both directions along $e_1$ in this layer, including the site itself just once. Each end is followed by a noncore site of the same outer cube. Thus the length is exactly $k$, and both endpoints and their neighbors are visible within $\lfloor M/5\rfloor$. This proves the observation property used in Lemma~\ref{lem:select}.

Suppose that a measurable equivariant solution exists. Its law is stationary and mixing along every coordinate direction, since the source $(X,U)$ is iid. The mode is the same at all sites, so it is almost surely constant. In mode two the color is constant along $e_2$. By mixing it is almost surely one fixed color, which contradicts $c_v\ne c_{v+e_1}$.

In mode one fix a layer and a coordinate line. A one-sided infinite occupied run with a finite endpoint has probability zero. Indeed, for either orientation there is at most one such endpoint on the line and the probability of an endpoint at a specified site is constant along the line. The event that the whole line is occupied is invariant under the shift along it, so it has probability zero or one. Probability one is impossible, since the parity bit would then alternate along that line. Its marginal would be fair and its correlation at even separations would contradict mixing.

There are only countably many lines and finitely many layers. The product description of components now implies that every component is finite almost surely. By Lemma~\ref{lem:scale} all cores have a common finite side $k$, and by Lemma~\ref{lem:descent} every site is within distance $2k^2$ of a witness start. But almost surely there is an all-zero cube of every finite side, by independence on disjoint translates and a countable intersection. A zero box of radius $2k^2+b$ precludes a start within $2k^2$ of its center, since $0^b\notin W$. This is a contradiction, even if $k$ is selected after seeing all the input and marks.

\subsection{Placing the cubes}

The rule may choose a different common size for each radius. A net of well-spaced centers gives a cover with bounded overlap. Coloring the centers keeps cubes from the same layer apart. We give the locality estimate because the size of a cube grows with $r$. Gaps in the net are made much less likely than $e^{-R^d}$, by using long identifiers. Their bit length enters the radius bound only through color reduction.

\begin{lemma}\label{lem:net}
There are constants $q=q(d)$, $A_d$ and $c_d>0$ with the following property. For each sufficiently large power of two $R$, a translation-equivariant rule using only the independent marks, of radius at most $A_d R(1+\log^* R)$, outputs a set $S$ of centers with colors in $[q]$ such that
\begin{enumerate}
\item Distinct centers are at sup-distance greater than $R$, and centers of the same color at distance greater than $32R$, for every realization.
\item The probability of a gap satisfies $\PP\{\Lambda_{2R}\cap S=\varnothing\}\le \exp(-c_d R^{2d})$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the scales $s=1,2,4,\ldots,R$ in order, starting with every vertex active. At scale $s$ join active points at positive sup-distance at most $s$. They were separated by more than $s/2$ at the preceding step, which is also true initially for $s=1$. Thus degrees are bounded by a constant depending only on $d$, by packing disjoint cubes of radius $s/4$ in a cube of radius $5s/4$ in $\mathbb R^d$.

Give active points fresh independent uniform identifiers from $[H]$, with $H=2^{R^{2d}}$, using independent portions of their marks for the different stages. Delete both endpoints of every edge with identical identifiers. On the remaining graph the identifiers are a proper coloring. Reduce it to a constant number of colors by Lemma~\ref{lem:reduce} and go through the colors in order, keeping a point if no previously kept neighbor is present. Only the kept points remain active for the next scale. They are separated by more than $s$. Every point that was active and was not deleted for an identifier collision lies within $s$ of a kept point by maximality.

After the last scale apply the same collision deletion and color reduction once more on the surviving points, now joining points at sup-distance at most $32R$. Keep all the remaining colored points. This graph too has bounded degree, at most $65^d$ by packing. This proves the separation requirements, including on inputs with collisions.

\paragraph{Locality.}
The reduction is Lemma~\ref{lem:reduce}, with at most $H$ colors at the start and a degree bound depending only on $d$. Choose $q$ to bound the resulting palettes. The number of rounds is fixed in advance, and $\log^*H=\log^*(2^{R^{2d}})=\log^*R+O_d(1)$. At scale $s$ a graph round costs radius at most $s$ in the lattice, and the greedy sweep takes at most $q$ rounds. The total radius is at most a constant times
\[
 (1+\log^* H)\Big(\sum_{j=0}^{\log_2 R}2^j+32R\Big)
       =O_d\big(R(1+\log^* R)\big).
\]

\paragraph{Coverage.}
Starting at the origin, follow a survivor within distance $s$ at every scale. Unless a point on this route is deleted for a collision, the accumulated displacement is at most $\sum_s s=2R-1$. If also the last point survives the final coloring, the origin is covered. A sufficient event is that, in each round of identifier assignment, all identifiers on $\Lambda_{34R}$ are distinct, including those assigned in advance to inactive points. Indeed every possible point on the route is in $\Lambda_{2R}$, and each neighbor involved in its collision test is within $32R$. A union bound gives a failure probability at most
\[
 (2+\log_2 R)\,|\Lambda_{34R}|^2\,2^{-R^{2d}}\le \exp(-c_d R^{2d}).
\]
Only the coverage estimate is probabilistic.
\end{proof}

\subsection{Routing to a witness}
For a large power of two $R$ put $k=6R+1$. The rule uses mode one. At each center $z\in S$ of Lemma~\ref{lem:net} put a core $z+[-3R,3R]^d$ and the concentric outer cube of side $5k$ in the layer given by its color. The outer cube has radius $15R+2$, and $30R+4<32R$. So outer cubes of one layer have a gap of more than one lattice step between them, and they create no spurious elementary squares with three occupied corners. The test region has side $3k<32R$, so it contains at most one anchor from any given layer. All comparisons of sizes hold, since every core has side $k$.

Draw a directed edge from a center to another if their colors differ and the second anchor is in the first test region. Call a center a source when a witness starts in its core. Write $j(z)$ for the minimum number of edges on a path from $z$ to a source, with $j(z)=\infty$ if no such path exists. Use the following choices.
\begin{itemize}
\item At a source give rank zero and stop. If designations are used, select the first witness start in lexicographic order relative to the anchor.
\item For $1\le j(z)<k$, assign rank $j(z)$ and point to an outgoing neighbor $z'$ with $j(z')=j(z)-1$, breaking ties by layer.
\item For $j(z)\ge k$, assign rank zero and stop without a witness. Leave all designation bits zero.
\end{itemize}
All scans are filled by their actual recurrences, including at an unsuccessful stop. Every genuine pointer reaches a cube with a strictly smaller rank. The only possible violations are a missing cover at a site or the terminal test at the upper corner of an unsuccessful stopping core. In particular the counter fields can still be filled at such a stop.

Each edge moves by less than $2k$. Computing $j(z)$ truncated at $k$ uses centers out to distance $2k^2$ and an additional $O(k)$ for their input and witness segments. To fill fields at a site one also inspects the cubes containing it and the cubes they compare with, an extra $O(k)$ before computing their ranks. Together with Lemma~\ref{lem:net} this gives radius at most $C_0R^2$. This bound concerns the sites read by a rule. The number of auxiliary fields affects only local computation.

Suppose that $z$ is a center, that some site $x\in\Lambda_{R^2}(z)$ is a witness start, and that every site of $\Lambda_{R^2}(z)$ has a center within distance $2R$. Go from $z$ to $x$ inside this box in at most $R$ steps of length at most $R$. Replace every point on the way except $z$ by a center within distance $2R$ of it. Delete consecutive repetitions. Consecutive centers are then at distance at most $5R<k$. They therefore have different colors and there is an arrow from the first to the second. The last one is within $2R$ of $x$, so its core contains $x$. Hence $j(z)\le R<k$.

A failed stopping test at $v$ has center $z$ within $3R$ of $v$. The preceding route shows that either there is a gap within $R^2$ of $z$ or no witness starts within $R^2$ of $z$. An uncovered $v$ is itself a gap. All arguments are local and lift without identifications when $N\ge4C_0R^2$, increasing $C_0$ if necessary. This completes Lemma~\ref{lem:interface}.

\section{Polynomial radii under a fixed law}\label{sec:q18}
This section proves Theorem~\ref{thm:q18}. When $F(k)$ is of order $\log k$, the constants in Theorem~\ref{thm:transfer} leave room between two powers of $n$. We close it by matching the leading volumes in the routing and in the obstruction.

\subsection{Why a fixed law restricts the exponent}\label{sec:q18upper}
The necessity in Theorem~\ref{thm:q18} applies to every finite verifier. A direct search for the optimal rule faces two problems. The marks are continuous, and an arbitrarily small loss of success might cross the threshold $1/2$. We handle the loss by changing the torus size.

\paragraph{Finite search.}
For each $N$, set $H=100n^2$. Using the law oracle, find a rational law within $1/(100n)$ of $\mu$ in total variation. For example, round probabilities down to sufficiently many binary places and assign the missing mass to the last symbol. At each radius through $\lfloor N/2\rfloor$, enumerate all translation-invariant local tables using independent uniform marks in $[H]=\{1,\ldots,H\}$. Test success by finite enumeration with the rational law. Let $B_N$ be the first radius attaining $2/5$, or $N$ if none does. Any table passing this test succeeds with probability at least $0.39$ under the true law, by coupling the $n$ inputs.

Whenever $\rad_n$ is finite, $B_N\le\rad_n$. Indeed, sample a dictionary of $H$ independent continuous marks. At a site with discrete mark $i$ substitute dictionary entry $i$ in the original rule. Average the success indicator on distinct index assignments only, counting collisions as failures. For each such assignment, sampling the dictionary recovers the original law of the marks, including their reuse in overlapping views. The collision probability is at most $\binom n2/H<0.005$. Some \emph{fixed} dictionary therefore gives success greater than $0.49$ under $\mu$, which passes the rational test. Freezing it leaves an ordinary finite table.

\paragraph{Restoring the threshold.}
Suppose $\rad_n=n^{\gamma+o(1)}$ with $\gamma<1/d$. Then $r=B_N=o(N)$. Set $b=2(r+w)+1$, where $w$ is the verification radius. A side-$b$ block of constraints reads a box of side $2b-1$. At least $\lfloor N/(2b)\rfloor^d$ disjoint such views fit. If $u$ is the probability that a block contains a violation, independence gives
\[
 0.39\le (1-u)^{\lfloor N/(2b)\rfloor^d},
 \qquad u\le C_d(b/N)^d .
\]
Run the table with $N$ frozen on side $N'=\lfloor N/C\rfloor$ for a sufficiently large fixed $C$. Each block has the same law because $b=o(N')$. Cover the smaller torus by at most $\lceil N'/b\rceil^d$ blocks. Their union failure probability is at most $2^d C_d/C^d<1/2$ for all large $N$. Discrete marks are available from private uniforms. Consequently
\[
 \rad_{(N')^d}\ \le\ B_N\ \le\ \rad_{N^d}.
\]
Approximating $\log(1+B_N)/\log(N^d)$ by a rational to within $1/N$ now gives a sequence computable relative to $\mu$ with limit $\gamma$. This argument requires neither a uniform family of optimal algorithms nor an effective rate of convergence.

\paragraph{A concrete noncomputable example.}
Let $H_0$ be the set of positive indices of programs that halt on their own index in a standard enumeration. Then
\[
 \gamma_*=\frac{1+\sum_{i\in H_0}2\cdot4^{-i}}{3d}\in(0,1/d)
\]
is a fair-bit exponent. For the $j$th approximation simulate the first $j$ programs for $j$ steps. These finite sums converge. Yet a computable value would decide $H_0$. After subtracting preceding digits, the tail following place $i$ is at most $(2/3)4^{-i}$, smaller than the gap to $2\cdot4^{-i}$. Hence every digit could be recovered. This contradicts the diagonal argument for undecidability of self-halting.

\subsection{From a word probability to a radius}\label{sec:q18bridge}
For scale $k$ write $j=1+\lfloor\log_2 k\rfloor$. A \emph{start} at $y$ means that the word read from $y$ in direction $e_1$ belongs to a set $W_k$. Its length $m=m(k)$ is polynomial in $j$. A single deterministic machine, given binary $k$ and a one-sided input track, must decide in time polynomial in $j$ whether the first $m$ symbols belong to $W_k$. Require that $W_k$ omits the constant word on a distinguished symbol, and that two starts in one row at positive distance less than $m$ are incompatible.

\begin{proposition}[Calibration]\label{prop:q18cal}
Suppose the start probability under a fixed full-support iid law satisfies
\begin{equation}\label{eq:q18mass}
 q_k=(L+o(1))\,j/k^{2d},\qquad L>0.
\end{equation}
There is a total range-one task determined by $d$ and the word machine. Put
\[
 A=\frac{3^dL}{\log 2},\qquad \alpha=d+\frac A2.
\]
Let $D_r$ be the infimum probability of a violation at the origin on $\Z^d$, and $P_N^*(r)$ the supremum global success on $\T_N$, over radius-$r$ rules. As $r\to\infty$,
\begin{equation}\label{eq:q18profile}
 D_r=r^{-\alpha+o(1)},\qquad
 -\log P_N^*(r)=n\, r^{-\alpha+o(1)}\quad (r=o(N)).
\end{equation}
In particular, $\rad_n=n^{1/\alpha+o(1)}$. For any fixed $\eta>0$ the least radius for success at least $1-n^{-\eta}$ is
\begin{equation}\label{eq:q18confidence}
 n^{\min\{(1+\eta)/\alpha,\,1/d\}+o(1)} .
\end{equation}
The worst-case radius is $\Theta(N)$.
\end{proposition}

\paragraph{The cost of a hole.}
For any finite set $Q$ of distinct positions in $\Z^d$ or on a torus of side greater than $2m$,
\begin{equation}\label{eq:q18void}
 \log\PP(\text{no start in }Q)=-|Q|q_k\bigl(1+O(mq_k)\bigr).
\end{equation}
Here and below the error is uniform in the choice of $Q$. To see this, connect events with overlapping input segments. Each has at most $\Delta=2m-2$ neighbors. A start event $E$ is independent of the joint information from its nonneighbors and incompatible with each neighbor, including across a periodic seam. Condition on avoidance of any subset of other events. Writing $F$ for avoidance of the nonneighbors in the subset and $G$ for avoidance of its neighbors gives
\[
 \PP(E\mid F\cap G)=q_k/\PP(G\mid F).
\]
All conditioning events have positive probability by the omitted constant word. Induction on the subset size bounds this ratio between $q_k$ and $q_k/(1-2\Delta q_k)\le 2q_k$ for large $k$. Indeed, when there are neighbors the induction hypothesis bounds each of their conditional probabilities given $F$ by $2q_k$. With none the ratio equals $q_k$. Multiplying successive avoidance probabilities and taking logs proves~\eqref{eq:q18void}.

\paragraph{Where the constant comes from.}
A chain of at most $k-1$ pointers can search an asymmetric box of side $(3+o(1))k^2$. We will match this volume in both directions. By~\eqref{eq:q18void} the chance of an empty box is $k^{-A+o(1)}$. A rule can arrange that a bad region of volume $\Theta(k^{2d})$ costs just one failed check. This supplies the additional $d$ in $\alpha$ when $r=k^{2+o(1)}$.

\subsection{Choosing words by empirical counts}\label{sec:q18words}
We construct the word machines before proving Proposition~\ref{prop:q18cal}. The main point is that all words with the same symbol counts have the same probability for \emph{every} iid law. This lets us prescribe a fraction of each class without knowing its probability.

\paragraph{Preventing overlaps.}
Choose two distinct symbols denoted $0,1$ in the alphabet $\Sigma$. Set
\[
 h=\lceil j^{3/4}\rceil,\qquad
 m=h+1+h^2,\qquad
 \mathcal C_j=0^h1\,(\Sigma^{h-1}1)^h.
\]
Only words in $\mathcal C_j$ may be selected. A second occurrence of $0^h$ inside a word is impossible. An overlap shorter than $h$ is also impossible since every word ends in $1$. Thus no nonempty proper suffix of one candidate is a prefix of another. The constant zero word is excluded.

For a count vector $t=(t_a)_{a\in\Sigma}$ with $\sum_a t_a=m$, let
\[
 B(t)=m!/\prod_a t_a!,\qquad
 \epsilon_j=1/\lceil j^{1/8}\rceil .
\]
Call $t$ typical when $\max_a|t_a/m-\mu_a|\le\epsilon_j$. By Hoeffding's inequality and a union bound, the total mass of atypical classes is at most
\[
 2|\Sigma|\exp(-2m\epsilon_j^2)=\exp(-\Omega(j^{5/4}))=o(j/k^{2d}).
\]
In every typical class, the fraction of candidates is at least $\exp(-O_\mu(h))$. Indeed, expose the $2h+1$ forced symbols under uniform sampling without replacement. Each has conditional probability at least $\min_a\mu_a/2$ for large $j$. Since $h=o(j)$, this fraction exceeds $Cj/k^{2d}$ for every fixed $C$ eventually. Rounding a count down in each class loses total mass at most $(m+1)^{|\Sigma|}(\max_a\mu_a)^m=o(j/k^{2d})$.

\paragraph{One verifier for all biases.}
In the binary case, in the class of weight $t$ take the first
\begin{equation}\label{eq:q18shift}
 \left\lfloor \binom{m}{t-1}\frac{j}{k^{2d}}\right\rfloor
\end{equation}
candidates in lexicographic order, taking all when necessary and interpreting $\binom m{-1}=0$. Before rounding, the fraction of the class requested is
\[
 \frac{\binom m{t-1}}{\binom m t}\frac j{k^{2d}}
 =\frac t{m-t+1}\frac j{k^{2d}}.
\]
On typical classes the multiplier tends uniformly to $p/(1-p)$. There are enough candidates there. The rounding and atypical bounds give~\eqref{eq:q18mass} with $L=p/(1-p)$. The verifier contains no parameter depending on $p$. This proves~\eqref{eq:q18bias} given the proposition.

\subsubsection{One fixed law and a varying verifier}
Fix $\mu$ and suppose $\gamma$ is limit-computable relative to $\mu$. Then
\[
 L=\frac{2\log 2}{3^d}\left(\frac1\gamma-d\right)
\]
is a positive limit of rationals printed using the same oracle. Indeed, approximate $\log 2$ by rational partial sums of $\sum_{i\ge1}2^{-i}/i$ and apply the formula to successive rational approximations to $\gamma$, using a default whenever an expression is undefined or nonpositive. Take a fixed program printing such a sequence of positive rationals, each encoded by a binary numerator, denominator and end marker.

\paragraph{Fair bits and other computable laws.}
Use an ordinary program without an oracle. Run it for $j$ steps and let $L_j$ be the last complete output, defaulting to $1$. In every class take the first
\begin{equation}\label{eq:q18printer}
 \left\lfloor B(t)\,L_j\,j/k^{2d}\right\rfloor
\end{equation}
candidates, capped at the available number. Although the program may take arbitrarily long between outputs, the number of completed outputs tends to infinity. Thus $L_j\to L$. The typical-class and rounding estimates give~\eqref{eq:q18mass}.

\paragraph{Arbitrary fixed law.}
There is no real oracle in the verifier. For a dyadic coordinate of $\mu$, hardwire its terminating expansion in the program. For the other coordinates the verifier uses only the counts in the proposed word. Simulate the oracle program for at most $j$ steps. To answer a query for digit $b\ge1$ of $\mu_a$, require $b\le j$ and that
\[
 [t_a/m-\epsilon_j,\ t_a/m+\epsilon_j]
 \ \subset\ (u2^{-b},(u+1)2^{-b})
\]
for some integer $0\le u<2^b$. Return the common digit. If this test fails, end the simulation immediately. Use the last completed output $L_{j,t}$, with the same default, in place of $L_j$ in~\eqref{eq:q18printer}. On any malformed query or completed output, including a nonpositive numerator or denominator, stop and use $1$. This makes the test total even on atypical inputs.

For typical classes, every answer given is correct. For any fixed finite prefix of the true computation, the finitely many queried nondyadic coordinates have positive distance from the relevant dyadic boundaries. Once $2\epsilon_j$ is smaller than these distances and $j$ exceeds the prefix length and the indices involved, \emph{every} typical class executes that prefix. Thus $L_{j,t}\to L$ uniformly over typical classes. The estimates again imply~\eqref{eq:q18mass}. No correctness on atypical classes is needed.

\paragraph{Computational cost.}
All these tests run in time polynomial in $j$ on a deterministic one-tape machine. After checking the fixed positions, compute the lexicographic rank within the candidates of the given class. For each free position try each smaller letter and count completions by the multinomial coefficient on remaining free positions after reserving all forced symbols. Negative remaining counts contribute zero. Summing and adding one gives the rank. The integers have $O(m\log m+j)$ bits, and the simulation prints at most $O(j)$ bits. Integer powers and roots here use exact integer comparisons. Standard tape scans for these operations cost polynomial time. In particular, the cutoff ensuring that all computations fit below can be fixed independently of the convergence rate.

\subsection{Checking a general word machine}\label{sec:q18geom}
Use the ranked cubes of Section~\ref{sec:cubes} with the first-band cutoff from Section~\ref{sec:above}. Increase the constant number of layers as specified in Subsection~\ref{sec:q18route}. We change only the witness test at stops. The proofs of Lemmas~\ref{lem:scale} and~\ref{lem:descent}, the readout on odd tori and the argument of Lemma~\ref{lem:select} use no special property of that test.

\paragraph{Checking the word machine.}
Each core has designation bits, zero outside the core. Check their saturated count at the upper core corner only. Require one at a stop and zero at a pointer. In each $(e_1,e_2)$-slice of the outer cube, flag the row and column of a designation by OR scans and broadcast the slice OR. Only active slices run the machine. Let the designated position have column $x$ and row $y$, numbered from zero, so $2k\le x,y<3k$. The following describes equations on finite tracks, with no coordinates stored.
\begin{enumerate}
\item Copy the input on row $y$ along columns to an immutable track. In the bottom band write a binary counter with one increment per row, starting from an imaginary zero row. Low bits are on the left. Each site checks
$D+2c_{\rm out}=D_{\rm below}+c_{\rm in}$,
where the incoming carry is from the left or one at the left face. Require no final carry. On the last row of this band the value is $k$. A suffix OR from the right distinguishes significant positions through the last one bit. Copy the delimited digits down to the bottom.
\item Mark the whole-square diagonal by the same boundary and copying rule used for lengths. Its intersection with the designated column identifies row $x$, flagged across the slice. From the bottom row shift the delimited digits right by one per subsequent row through row $x$, padding by blanks. A vertical scan distinguishes rows before and after the flag. The digits now begin at column $x$.
\item Initialize the machine on that row with its head at column $x$, binary $k$, blank work tracks and the copied input starting there. The flagged column $x$ is the left tape boundary. Each later cell checks the deterministic update from the three cells below, with fixed boundary padding and exits forbidden. Halt states persist. A top-row OR must find an accepting head.
\end{enumerate}

Thus the unique initial head and deterministic updates force the actual computation. For large fixed $k_0$ the time, tape and input lengths are all below $k$, with more than $k$ cells available above and to the right. All scans reset at their own box boundaries, and diagonal steps use padding on crossing a face. The checks read only $\Lambda_1$. They impose equations locally even for unbounded components. At a stop with no designation one can satisfy every equation except the single upper-corner count test.

\subsection{Lower bound by selecting a scale}\label{sec:q18lower}
Suppose a first-mode labeling is valid on an odd torus. From a covering core at $v$, follow the pointers for at most $k-1$ steps. Each anchor displacement is in $[-k,2k-1]^d$. The two core offsets together contribute a difference in $[-(k-1),k-1]^d$. Hence there must be a start in the image modulo $M$ of
\begin{equation}\label{eq:q18need}
 v+[-k^2,2k^2]^d .
\end{equation}
The asymmetry matters. A symmetric radius-$2k^2$ estimate would change the exponent.

Set $t=2r+3$, $M=25t$. As in Lemma~\ref{lem:select}, run the rule on $\T_M$ with its parameters frozen. If the failure probability is $\delta<1/4$, there is a fixed $k_0\le k<M/5$ such that success in mode one at scale $k$ has probability at least $1-2\delta$. In particular there is no conditioning on the input when estimating a hole probability.

\paragraph{Cost on the auxiliary torus.}
The selected $k$ is fixed before looking for a hole. Let $Q$ be the image in~\eqref{eq:q18need} at zero, counting residues only once. Then $2\delta\ge\PP(\text{no start in }Q)$. By~\eqref{eq:q18mass} and~\eqref{eq:q18void}, for growing $k$ the negative log of this last probability is at most
\[
 (1+o(1))q_k\min\{(3k^2+1)^d,M^d\}
 \le (A+o(1))\log k\min\{1,(M/(3k^2))^d\}
 \le (A/2+o(1))\log M .
\]
Indeed, below $\sqrt{M/3}$ use $\log k$ directly, and above it use that $(\log k)/k^{2d}$ decreases. Bounded $k$ give a positive lower bound on the hole probability by forcing the omitted constant symbol throughout the finitely many tested segments. Including $\delta\ge1/4$ yields $\delta\ge t^{-A/2-o(1)}$.

\paragraph{Transferring violations.}
Stationarity gives site error at least $\delta/M^d$ on $\T_M$, hence also on $\Z^d$ for the same rule. Partition $\T_M$ into $25^d$ blocks of side $t$. A block has a violation with probability at least $\delta/25^d$. Its full view has side $t+2(r+1)=4r+5<M$, so the same bound holds on $\T_N$ for $N\ge4r+5$. Packing $\lfloor N/(4r+5)\rfloor^d$ independent copies proves
\[
 D_r\ge r^{-\alpha-o(1)},\qquad
 -\log P_N^*(r)\ge n\,r^{-\alpha-o(1)}.
\]
On constant zero input, mode one is impossible on $\T_M$, so $\delta\ge7/8$. The block argument forces worst-case radius $\Omega(N)$. Full visibility gives the reverse bound by using the minimum private mark as a common origin and coloring in mode two.

\subsection{Matching the reachable volume}\label{sec:q18route}
Put $s=k-1$. We construct a rule on $\Z^d$ at scale $k$ with radius $O(k^2\log k)$ and site error at most $k^{-2d-A+o(1)}$. The centers use only private marks. Take a dyadic $R$ with $s^2/8<R\le s^2/4$.

Use Lemma~\ref{lem:net} with the last coloring graph joining points within $128R$ instead of $32R$. The packing bound on its degree is still constant and the collision estimate uses $\Lambda_{130R}$ instead of $\Lambda_{34R}$. This gives centers determined by marks alone, separated by more than $R$, with equal colors separated by more than $128R$. The probability of no center within $2R$ of zero is at most $\exp(-c_dR^{2d})$.

\paragraph{A patch at each center.}
For a center $z$ consider all anchors
\[
 a_i=z+s i,\qquad i\in\Z^d,\qquad \|s i\|_\infty\le4s^2.
\]
Use the layer given by the center color and $i\bmod 8$ coordinatewise. This fixes the number of layers independently of $k$. Within a patch, distinct same-layer anchors are at distance at least $8s$. Between patches of one color their distance exceeds $128R-8s^2>8s^2$. Thus for large $k$ same-layer outer cubes are separated by more than one lattice step, and a test region sees at most one anchor of any given layer.

Draw arcs inside a patch from $i$ to $i+u$ for every nonzero $u\in\{-1,0,1,2\}^d$ whose endpoint is in the patch. They change layer and are legal since $-s\ge-k$ and $2s<2k$. Call a core a source when a word starts in it. Keep only anchors at directed distance at most $s$ from a source, measured along paths \emph{to} the source. Use this distance as rank, point along a shortest path, and stop at sources with a genuine designation. Break ties by relative lexicographic order. Pruning leaves the chosen paths intact.

\subsubsection{Coverage and the cost of a failed patch}
For $v\in\Lambda_{2R}(z)$, it suffices to have a start $y$ in
\begin{equation}\label{eq:q18suff}
 v+[-s^2,2s^2]^d .
\end{equation}
To prove this, take indices $i=\lfloor(v-z)/s\rfloor$ and $i'=\lfloor(y-z)/s\rfloor$ coordinatewise. Their cores contain the respective sites. The integer bounds $-s\le i'_a-i_a\le 2s$ follow by translating the floors. Both anchors are within $2R+2s^2+s\le4s^2$ of $z$. In each coordinate realize the required difference in at most $s$ steps by moving monotonically, using $-1$ for negative and $1,2$ for positive displacements. Pad with zeros and perform the moves simultaneously, dropping all-zero steps. The path stays in the rectangle between the indices and reaches a source. Thus the first core is retained. Equations~\eqref{eq:q18need} and~\eqref{eq:q18suff} have the same leading volume $3^d k^{2d}$.

\paragraph{Bad patches.}
Call a patch bad if a site within $2R$ remains uncovered by its retained cores. For a fixed center the probability is at most $k^{-A+o(1)}$. Indeed, use a mesh of step $b=\lfloor s^2/j\rfloor$ covering $\Lambda_{2R}(z)$ to distance $b$, with $O_d(j^d)$ mesh points. If a box in~\eqref{eq:q18suff} is empty, the corresponding box about a nearest mesh point trimmed by $b$ on each face is empty. Each trimmed box contains $(3s^2-2b+1)^d=(3^d+o(1))k^{2d}$ sites. Equations~\eqref{eq:q18mass} and~\eqref{eq:q18void} give hole probability $k^{-A+o(1)}$ per box. The mesh factor is $k^{o(1)}$.

In each bad patch add the anchor $z$ to the source set and recompute the distances, pruning and pointers. Every site within $2R$ is now covered, since its index lies in $[-s,s]^d$ and can reach index zero in at most $s$ steps. At this extra source leave the designation empty if no start is available. This costs at most one violation, at $z+(k-1)\mathbf 1$, where $\mathbf 1$ is the all-ones vector. All other fields can be filled by the actual scans. Comparisons across patches remain valid since all cubes have side $k$ and each named target is unique.

\paragraph{Site error.}
A fixed site is a center with probability $O_d(R^{-d})$ by separation and stationarity. Conditional on the centers, the input law is unchanged. Since the possible failed check is a fixed translate of its center, the probability of a violation at the origin is at most
\[
 k^{-\omega(1)}+O_d(R^{-d})\,k^{-A+o(1)}
 \le k^{-2d-A+o(1)} .
\]
The first term covers a gap in the centers. All decisions inside a patch use a box of radius $O(k^2)$ after finding the centers. Filling comparisons requires only the cubes meeting the outer cube under consideration. Thus the rule is translation-equivariant with the stated radius.

\subsection{From local error to global success}\label{sec:q18end}
For any large $r$, take $k=\lfloor c\sqrt{r/\log r}\rfloor$ with $c>0$ small enough that the preceding rule has radius at most $r$. Since $\log k=(1/2+o(1))\log r$, its site error is at most
\[
 u=r^{-d-A/2+o(1)}=r^{-\alpha+o(1)} .
\]
This proves the upper bound for $D_r$. If $r=o(N)$, the constraint view fits on $\T_N$, so the same local rule has the same marginal error there.

\paragraph{Simultaneous success.}
Even when $nu$ is large, the probability of no violation is at least $\exp(-4nu)$. To verify this directly, join two site events when their radius-$(r+1)$ views intersect. The degree is $\Delta=O_d(r^d)$ and $\Delta u=o(1)$ since $\alpha>d$. Any event has conditional probability at most $2u$ given avoidance of an arbitrary subset of the others. Indeed, argue by induction on subset size. Condition first on avoidance of nonneighbors, leaving probability at most $u$ by joint independence from them. When the subset includes neighbors, the induction hypothesis and the union bound give conditional probability at least $1-2\Delta u\ge1/2$ of avoiding them as well. Dividing by this probability proves the claim. The same induction ensures positivity of all conditioning events by multiplying the preceding avoidance bounds. Thus
\[
 P_N^*(r)\ge(1-2u)^n\ge \exp(-4nu).
\]
Together with Subsection~\ref{sec:q18lower} this proves~\eqref{eq:q18profile}.

\paragraph{Inverting the estimate.}
At radii $r=\lfloor n^\beta\rfloor$ for $0<\beta<1/d$ we have
\[
 -\log P_N^*(r)=n^{1-\alpha\beta+o(1)} .
\]
For $\beta<1/\alpha$ the optimal success tends to zero. For $\beta>1/\alpha$ the constructed rule succeeds with probability tending to one. This gives the claimed constant-success exponent. For success at least $1-n^{-\eta}$ compare the last display to $-\log(1-n^{-\eta})\sim n^{-\eta}$. Exponents strictly below $(1+\eta)/\alpha$ fail, and those strictly above it suffice as long as $\beta<1/d$. When the threshold reaches or exceeds $1/d$, use full visibility for the upper bound. This proves~\eqref{eq:q18confidence} including the boundary in the exponent sense. It completes Proposition~\ref{prop:q18cal} and Theorem~\ref{thm:q18}.

\subsection{Why cycles are different}\label{sec:q18cycle}
For completeness, the iid case of the finite-word criterion in \cite{path} gives a short proof on cycles. We include the reduction to a general range-$w$ verifier and the constant-success argument.

\begin{proposition}[Cycles]\label{prop:q18cycle}
On oriented cycles with any fixed full-support iid input law, either radius $O(\log n)$ suffices with success at least $1-1/n$, or every rule achieving success at least $1/2$ requires radius $\Omega(n)$.
\end{proposition}
\begin{proof}
Increase $w$ to at least one. A state at the cut before site $i$ records the preceding $2w$ input-output pairs. Reading an input letter $a$, a transition guesses its output, checks the constraint centered $w$ sites back, then shifts the state by one pair. Let $Q$ denote the finite state set and $R_x$ the binary relation obtained by reading a word $x$. Concatenation is composition in reading order. A closed walk for a cyclic input gives exactly a valid choice of outputs by reading the appended symbols. Conversely valid outputs give such a walk.

Suppose there are words $u,v$ of the same length $h\ge1$ and a state $q$ with
\begin{equation}\label{eq:q18loop}
 (q,q)\in R_v R_x R_u \qquad\text{for every nonempty word }x .
\end{equation}
Select cuts with $u$ immediately to the left and $v$ immediately to the right whose private mark is strictly smallest among marks at cuts within distance $2h$. Each cut has a fixed positive selection probability, and selections more than $4h$ apart are independent. Consecutive selected cuts are separated by more than $2h$. With probability at least $1-1/n$ every interval of length $C\log n$ contains a selected cut, by using disjoint trials and a union bound. Assign $q$ at each selected cut. The intervening input is $vxu$ with $x$ nonempty, so choose a canonical path from $q$ to $q$ for it. Each site can find its bounding cuts and compute its output with radius $O(\log n)$, using a default if the search fails.

Otherwise, fix a radius-$r$ rule and let $h=r+2w+1$. The actual state at a cut is determined by the inputs and marks in the $h$ sites on each side. For $n$ sufficiently large compared with $h$, some triple $(R_u,R_v,q)$ of left relation, right relation and actual state has probability at least $c>0$ depending only on the finite state set. By failure of~\eqref{eq:q18loop}, there is a nonempty $x$ with $(q,q)\notin R_vR_xR_u$. Its length may be bounded by a fixed $K$, since only its relation matters and there are finitely many.

Take two such windows with the second cut $2h+|x|$ sites after the first. Both triples occur and the gap spells $x$ with probability at least $c^2(\min_a\mu_a)^K$, by independence. The intervening states cannot all follow legal transitions. Disjoint blocks of length $4h+K$ give independent obstructions, so success is at most $(1-c^2(\min_a\mu_a)^K)^{\lfloor n/(4h+K)\rfloor}$ whenever $4h+K\le n$. This proves the linear lower bound.
\end{proof}

\section{Open problems}
\begin{question}
Theorem~\ref{thm:q18} determines the radius up to a factor $n^{o(1)}$. For which $0<\gamma<1/d$ is there a task with $\rad_n=\Theta(n^\gamma)$ under fair bits?
\end{question}
\begin{question}
Which functions occur under fair bits? Can one characterize feasible growth rates above the gap, including the iterated logarithm of Theorem~\ref{thm:plain}?
\end{question}
\begin{question}
What gap holds on regular trees with iid input labels? The volume of a view grows exponentially, so the minimum-pattern argument only reaches radii of order $\log\log n$.
\end{question}
\begin{question}
For tasks without input on $\Z^d$, $d\ge2$, how small can $D_r$ be without an exact solution? Theorem~\ref{thm:resample} gives $D_r\ge c r^{-d}$. If a valid labeling exists, $D_r=O(1/r)$ by the last paragraph of Appendix~\ref{sec:infinite}.
\end{question}

\clearpage
\appendix
\section{Two local speedups}\label{sec:cells}
\subsection{A local lemma in radius \texorpdfstring{$O(\log^*n)$}{O(log* n)}}
\begin{lemma}[Color reduction]\label{lem:reduce}
Consider a graph of degree at most $\Delta$ on lattice sites, in which adjacent sites are within sup-distance $h$, and a proper coloring of it with colors in $[m]$. A rule that reads the graph and the colors within distance $O_\Delta(h(1+\log^*m))$ computes a proper coloring whose number of colors depends only on $\Delta$.
\end{lemma}
\begin{proof}
For $m=1$ there is nothing to prove. Otherwise this is standard, cf.~\cite{linial}, and we give a direct version. Encode colors by $b=\lceil\log_2 m\rceil$ bits. Each vertex records a set of at most $\Delta$ pairs. For each neighbor record the first bit position where their colors differ and the vertex's own bit there. The endpoints of an edge record opposite bits at their first differing position, and neither can record both bits at that position. Thus this is a proper coloring with at most $(1+2b)^\Delta$ colors. Two iterations reduce a sufficiently large palette $m$ to at most $\log_2 m$, since $(1+\log\log m)^{O_\Delta(1)}=o(\log m)$. So $O_\Delta(1+\log^*m)$ iterations reach a palette whose size depends only on $\Delta$, and each iteration costs radius $h$.
\end{proof}

Let the lattice be $\Z^d$ or a torus, and fix an input $x$. Every site $v$ has an independent random variable $\sigma_v$ with finitely many values, all with the same law. There is a \emph{bad event} $B_v$ that depends on $x$ and $\sigma$ in $\Lambda_\rho(v)$, in the same way at every $v$. We look for values of $\sigma$ for which no bad event holds. If the bad events are very unlikely, such values can be found in a short radius.

\begin{proposition}\label{prop:lll}
There is $\varepsilon_d>0$, depending only on $d$, and for every $\rho\ge0$ there is $A$, depending on $d$ and $\rho$, with the following property. For every $H\ge1$ there is a rule of radius at most $A(1+\log^*H)$ that reads an input $x$ and an identifier in $[H]$ at every site, on $\Z^d$ or on any $\mathbb T_N$ with $N\ge A$. If any two sites within distance $6\max(1,\rho)$ of each other have different identifiers, and
\[
 \PP(B_v)\le\varepsilon_d(\rho+1)^{-d}\qquad\text{for every }v,
\]
then it outputs values $\sigma_v$ for which no bad event holds.
\end{proposition}
\begin{proof}
Put $s=\max(1,\rho)$ and $B=7^d$, and choose $\varepsilon_d$ with $3^d\varepsilon_d<(2B)^{-B}$.

\emph{Cells.} Join any two sites within distance $6s$. By assumption the identifiers are a proper coloring of this graph, and Lemma~\ref{lem:reduce} turns it into a proper coloring with boundedly many colors in radius $O(1+\log^*H)$. The remaining steps have constant radius. Go through the colors and build greedily a maximal set $S$ of sites with mutual distances greater than $s$. Go through them again and give the points of $S$ new colors, such that points of $S$ within distance $6s$ have different colors. Since the cubes $z+[0,s]^d$, $z\in S$, are disjoint, $13^d$ new colors are enough. Each site joins a nearest point of $S$, which is within distance $s$, and ties are broken by the displacement. This divides the lattice into cells $C_z\subseteq\Lambda_s(z)$, $z\in S$.

Let $E_z$ be the event that $B_v$ holds for some $v\in C_z$. Its probability is at most $(2s+1)^d\varepsilon_d(\rho+1)^{-d}\le3^d\varepsilon_d<(2B)^{-B}$. It depends on variables in $\Lambda_{2s}(z)$ only, so only on cells $C_{z'}$ with $|z-z'|_\infty\le3s$. As the cubes above are disjoint, there are at most $B$ such $z'$ for each $z$, and conversely.

\emph{Choosing the variables.} Fix the variables cell by cell, in the order of the new colors. Let $P_z$ be the probability of $E_z$ when the variables fixed so far have their chosen values and the other variables in $\Lambda_{2s}(z)$ are random. This is an average over finitely many variables, also on $\Z^d$. At its turn a cell $C_{z'}$ chooses values for its variables that multiply each $P_z$ with $|z-z'|_\infty\le3s$ by at most $2B$. For a single $z$ a random choice fails to do this with probability at most $1/(2B)$, by Markov's inequality and because $P_z$ stays zero once it is zero. So good choices exist, and the cell takes the first such choice in the support in a fixed order using relative coordinates. Cells of equal color are more than $6s$ apart, so they never influence the same $P_z$, and they can choose at the same time.

Each $P_z$ is changed at most $B$ times. So at the end it is less than one. But then all variables are fixed and $P_z$ is zero or one. Hence it is zero for every $z$, and no bad event holds.
\end{proof}
Use fixed defaults on locally malformed identifier data. This rule uses no randomness beyond the identifiers. Results of this kind are known, see Section~\ref{sec:related}, and the proof is short enough to include.

\subsection{The pointwise worst-case gap}
For clarity we derive the worst-case implication in our probability convention. Suppose that on one sufficiently large torus, a rule of radius $r\le cN$ succeeds with probability at least $1/2$ on every input. Set $s=\max\{1,r+w\}$. Repeat an arbitrary input patch on $\Lambda_{2s}$ in $m=\lfloor N/(4s+1)\rfloor^d$ disjoint translates and fill the remaining input arbitrarily. The events of some violation in the respective inner $\Lambda_s$ are independent with a common probability at most $(\log 2)/m$. This follows by the packing argument of Section~\ref{sec:gap}, now using independence of the marks only.

Take $c$ small enough for this bound to be strictly below $(2B)^{-B}$ with $B=7^d$. Freeze $r$ and approximate the marks by finite strings as in Section~\ref{sec:gap}, keeping the strict bound for every patch. Every cell event in the proof of Proposition~\ref{prop:lll} is contained in the inner-box event just bounded. Its initial probability therefore suffices for the same argument, with no per-site estimate needed. The identifier step gives worst-case complexity $O(\log^* n)$ on all large tori. In the absence of this speedup the pointwise worst-case lower bound is $\Omega(N)$.

\subsection{Below the gap}
We adapt the ordered product construction of Grunau, Rozho\v n and Brandt \cite[Section~5]{grb} to a single successful size.

\begin{proposition}\label{prop:below}
Let $d\ge1$ and let the input be iid from a fixed full-support law. If $\liminf_n\mathcal R_n/\log^*n=0$, then some rule of bounded radius that reads no marks solves the task on every input on every large torus.
\end{proposition}
\begin{proof}
Take a sequence with $r=\rad_n=o(\log^*n)$ and choose a successful rule $f$ for each size. Let $D=2(r+w)+1$. By Section~\ref{sec:gap}, given any input pattern on the view of a constraint, it fails with conditional probability at most $(2D)^dn^{-1/2}$.

Let $m=\lfloor\log_2n\rfloor$ and let $(u_i)$, $i\in[m]^d$, be independent uniform marks. Divide a set $S\subset[m]$ of $dD$ numbers, in increasing order, into lists $S_1,\dots,S_d$ of length $D$. Give the site with coordinates $(i_1,\dots,i_d)$ in a cube of side $D$ the mark whose $j$-th index is the $i_j$-th element of $S_j$, for each $j$. These marks are independent. So for given $S$ and a given input pattern the constraint fails with probability at most $(2D)^dn^{-1/2}$. The number of choices of $S$ and of the pattern is at most $m^{dD}|\Sigma|^{D^d}=n^{o(1)}$, where $\Sigma$ is the set of input symbols. So we can fix values $u_i$ for which the constraint holds for all $S$ and all patterns.

Let $h=d(2r+1)$. In the same way each set of $h$ numbers in $[m]$ gives marks on $\Lambda_r$, and with these marks $f$ becomes a map from input patterns on $\Lambda_r$ to labels. This colors the $h$-subsets of $[m]$ with at most $C=b^{|\Sigma|^{(2r+1)^d}}$ colors, where $b$ is the number of labels. By Ramsey's theorem for hypergraphs there is a set $S$ of $dD$ numbers all of whose $h$-subsets have the same color, provided that $\log^*m\ge h+\log^*(dD)+\log^*C+C'$ for a certain constant $C'$, see \cite{cp} and \cite[Proposition~5.4 and its proof]{grb}. Indeed the right side is $o(\log^*n)$ because $\log^* C\le\log^*(r+2)+O(1)$, while $\log^*m\ge\log^*n-2$ for large $n$. Fix one such size. Let $F$ be the common map. Use the marks from $S$ on the view of a constraint. The marks in a smaller cube of side $2r+1$ come from $2r+1$ consecutive elements of each $S_j$, hence from an $h$-subset of $S$ that is divided in the same way. So $f$ gives the label $F(\cdot)$ there. Therefore $F$ satisfies the constraint for every input pattern, and it solves the task on every input on every torus of side at least $D$.
\end{proof}
\section{Exact solutions and small error}\label{sec:infinite}
\begin{theorem}\label{thm:resample}
Let the input be stationary, and let $\varepsilon_d$ be as in Proposition~\ref{prop:lll}. Suppose that some radius-$r$ rule satisfies, almost surely,
\begin{equation}\label{eq:cond}
 \PP\{\text{the constraint at }0\text{ is violated}\mid X\}<\varepsilon_d\,(r+w+1)^{-d}.
\end{equation}
Then an exact solution exists. In particular, for a task without input, either an exact solution exists or $D_r\ge\varepsilon_d(r+w+1)^{-d}$ for every $r$.
\end{theorem}
\begin{proof}
The conditional probability in \eqref{eq:cond} depends on the input pattern on $\Lambda_{r+w}$, so it takes finitely many values. By stationarity the bound holds at every translate on an invariant conull set. There is uniform slack over positive-probability patterns. As in Section~\ref{sec:gap}, we may replace the rule by a rule $f'$ that reads finitely many bits of each mark and still satisfies \eqref{eq:cond}. Let $\rho=r+w$ and $s=\max(1,\rho)$. Define $\sigma_v$ and $B_v$ as before, with a typical input $X$.

We need a proper coloring, with finitely many colors, of the graph that joins sites within distance $6s$, as an equivariant function of an independent part of the marks. Let $\Delta$ be its degree. Give $v$ the least color in $[\Delta+1]$ that is not taken by a neighbor with a smaller mark. This is well defined. Indeed a given simple path with $k$ vertices has decreasing marks with probability $1/k!$, and there are at most $\Delta^{k-1}$ paths from a given vertex, so almost surely there is no infinite path with decreasing marks. Local finiteness then implies that each vertex has a finite set of decreasing paths, almost surely simultaneously for all vertices. Use a constant default configuration on the invariant null exceptional set. From this coloring on, the proof of Proposition~\ref{prop:lll} applies on $\Z^d$ and gives values $\widehat\sigma$, as an equivariant function of the input and the marks, for which no $B_v$ holds. Then $f'(X,\widehat\sigma)$ is an exact solution.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}, the implication]
Let $m=(2(r+w)+1)^d$. By hypothesis some radius-$r$ rule has violation probability $p<\varepsilon_d\,\alpha^m(r+w+1)^{-d}$. Whether the constraint at $0$ is violated depends only on $X$ and $U$ in $\Lambda_{r+w}$. Every pattern of $X$ there that can occur has probability at least $\alpha^m$. So given any such pattern, the violation has conditional probability at most $p\,\alpha^{-m}<\varepsilon_d(r+w+1)^{-d}$. This is \eqref{eq:cond}.
\end{proof}

\paragraph{Relation to the Borel local lemma.}
For the infinite implication alone, one may take $\eps_d=1/(e4^d)$. Here are the details of the reduction to \cite[Theorems~1.11--1.12]{by}. After finite approximation restrict to the invariant conull set of configurations $(X,U)$ where all conditional bounds hold and the shift action is free. Freeness follows almost surely from the continuous marks. Introduce one finite-string variable per rooted configuration and a constraint reading the variables at its translates in $\Lambda_\rho$, using the fixed input at that root. The forbidden sets are Borel. The dependency graph has polynomial growth and maximum degree at most $(4\rho+1)^d-1$. If the common upper bound $p_0$ on violation probabilities satisfies $e p_0(4\rho+1)^d<1$, the cited result gives a Borel assignment. Reading it along the shift orbit and applying the finite rule gives an exact solution. The smaller constant used in the main text also supplies the finite-radius algorithm.

\begin{remark}\label{rem:patterns}
For the infinite-grid implication of Theorem~\ref{thm:threshold}, the argument uses independence only through the lower bound on pattern probabilities. It applies with a changed constant to every stationary input for which each pattern on $\Lambda_r$ that occurs has probability at least $e^{-C(r+1)^d}$, for every $r\ge0$. The constant $\varepsilon_d$ is very small and plays no role here. The proof by the Borel local lemma \cite{by} gives a better one.
\end{remark}

\begin{remark}\label{rem:dep}
A common lower bound on one-site probabilities cannot replace the iid assumption in Theorem~\ref{thm:threshold}. Let $Z_v$ be independent fair signs, and let $\kappa_h(v)$ be the site in $\Lambda_h(v)$ with the smallest of a family of independent uniform priorities. The input at $v$ consists of the products $Z_vZ_{v+e_i}$, $1\le i\le d$, and the bit $b_v=Z_vZ_{\kappa_h(v)}$. The task asks for signs $Y_v$ with $Y_vY_{v+e_i}=Z_vZ_{v+e_i}$ for all $i$. This input is finitely dependent. For large $h$ every symbol has probability at least $2^{-d-2}$, because with probability at least $\frac12$ the site $\kappa_h(v)$ is none of $v,v+e_1,\dots,v+e_d$. The rule $Y_v=b_v$ has radius zero. It violates the constraint at $0$ only if $\kappa_h(0)\ne\kappa_h(e_i)$ for some $i$, which has probability at most $d/(h+1)$. So the symbol probabilities have a common positive lower bound for all large $h$, while the error tends to zero. For large $h$ it is below any given positive bound that depends on $\alpha$, $d$ and $w$ only. But there is no exact solution. Indeed for an exact solution $Y_vZ_v$ would not depend on $v$. It would be a translation-invariant function of independent variables, hence almost surely a constant sign. Replacing $Z$ by $-Z$ does not change the input, so it does not change $Y$, but it changes this sign.
\end{remark}

Without inputs, an error below the threshold of Theorem~\ref{thm:resample} can be made much smaller still. Write $\tow(j)$ for a tower of twos of height $j$, rounding heights down, with $\tow(0)=1$.

\begin{corollary}\label{cor:tower}
Suppose there is no input. There are $c,c'>0$, depending on the task, such that either $D_r\ge c\,r^{-d}$ for all $r\ge1$, or $D_r\le1/\tow(c'r)$ for all large $r$.
\end{corollary}
\begin{proof}
If no rule of any radius $r_0$ has violation probability at most $\frac12\varepsilon_d(r_0+w+1)^{-d}$, the first alternative holds. Suppose that $f$ is such a rule. As before we may let it read finitely many bits of each mark and fail with probability at most $\varepsilon_d(r_0+w+1)^{-d}$. Proposition~\ref{prop:lll} applies with $\rho=r_0+w$. Put $a=6\max(1,\rho)$.

Let $j\ge1$ and $H=\tow(j)$, so $\log^*H=j$. Give the sites of $\Z^d$ independent uniform identifiers in $[H]$, run the rule of the proposition, and run $f$ on its output. This is a rule of radius $R\le A(1+j)+r_0$. Suppose that any two sites of $\Lambda_{R+w}$ within distance $a$ of each other have different identifiers. If $H>(2a+1)^d$, the identifiers outside $\Lambda_{R+w}$ can be changed one by one so that this holds on all of $\Z^d$. The labels on $\Lambda_w$ do not change, so the constraint at $0$ holds. Therefore
\[
 D_R\le\frac{(2(R+w)+1)^d(2a+1)^d}{\tow(j)}\le\frac1{\tow(j-1)}
\]
for large $j$. Take $j=\lfloor r/(2A)\rfloor$ and use monotonicity of $D_r$.
\end{proof}

The first alternative does not exclude an exact solution. For $d\ge2$ consider perfect matchings of the grid, in which each site is matched to one of its $2d$ nearest neighbors. The label of a site points to its partner, and the partner has to point back. This task has an exact solution \cite[Theorem~5.12 and Corollary~5.13]{gr}. On a torus of odd side $2r+3$ there is no perfect matching, so every rule violates at least one constraint there. The view of a constraint fits in this torus, hence $D_r\ge(2r+3)^{-d}$ for every $r$.

\begin{remark}\label{rem:alt}
For random inputs there is no analog of Corollary~\ref{cor:tower}. Let the input bits be independent and fair, and ask for $Y_v\in\{0,1\}$ with $Y_v=0$ if $X_v=1$ and $Y_v=1-Y_{v-e_1}$ if $X_v=0$. There is an exact solution. One looks back in direction $-e_1$ for the nearest input one, and the distance has an exponential tail. If the search stops after $r+1$ sites, the constraint at $0$ can fail only if one of the two searches from $0$ and $-e_1$ finds no one. So $D_r\le2^{-r}$. On the other hand $D_r\ge2^{-4r-3}/(2r+1)$. To see this, condition on $X=0$ at the $4r+2$ sites $te_1$, $-r\le t\le3r+1$. The outputs at $0$ and $(2r+1)e_1$ then have disjoint views and the same law, so they agree with probability at least $\frac12$. But if the $2r+1$ constraints at $e_1,\dots,(2r+1)e_1$ hold, these outputs are different.
\end{remark}

\paragraph{A general upper bound.}
For completeness, the estimate $D_r=O(1/r)$ from \cite{fin} has a short proof. Suppose the stationary input almost surely admits a valid labeling. For $r$ large put $a=\lfloor(r-w)/2\rfloor$. Each $v$ chooses the site $z$ of least mark in $\Lambda_a(v)$ and finds a canonical labeling of $\Lambda_{a+w}(z)$ legal at every site of $\Lambda_a(z)$, using a finite search in relative coordinates. This uses radius at most $2a+w$ and the search succeeds almost surely. Output the label at $v$. All sites in $\Lambda_w$ choose the same $z$ if the least mark in $\Lambda_{a+w}$ lies in $\Lambda_{a-w}$. Then $0\in\Lambda_a(z)$ and the constraint at zero holds. The complementary probability is $1-|\Lambda_{a-w}|/|\Lambda_{a+w}|=O(1/r)$.

\section{The cube task without ranks}\label{sec:plain}
Take the cubes of Section~\ref{sec:cube-rules} without ranks, pointers and modes, and require $p_d=1$ at each visible upper corner of a core, using the input scan of that section. Thus every finite core contains an input one. Call this the \emph{plain cube task}. It is simpler, but placing its cubes costs an iterated logarithm that cannot be avoided.

\begin{theorem}\label{thm:plain}
Let $d\ge2$. The plain cube task has a valid labeling for every input on $\Z^d$. Let the input bits be independent and fair. Then there is no exact solution, the optimal radius is $\Theta((\log n)^{1/d}\log^*n)$, and for all large $r$
\[
 \exp\!\left[-C_d\left(\frac{r}{1+\log^* r}\right)^d\right]\ \le\ D_r\ \le\ \exp\!\left[-c_d\left(\frac{r}{1+\log^* r}\right)^d\right].
\]
\end{theorem}
\begin{proof}[Proof of the upper bounds]
For a valid labeling occupy the whole lattice in one layer, put all band labels equal to two and use a checkerboard for parity. There are no boundaries, corners or anchors. All signals can be zero, and we set $p_1,\dots,p_d$ to one. The other layers are empty. There is no exact solution by the same argument as in Section~\ref{sec:cubes}. All components would be finite with a common side $k$, and the core covering the middle of an all-zero cube of side $2k+1$ would contain no one.

With $k=4R+1$ put a core $z+[-2R,2R]^d$ and the concentric outer cube at every center $z$ of Lemma~\ref{lem:net}, and fill in the other fields. This is a rule of radius $O_d(R(1+\log^*R))$. Only two checks can fail. A site may be uncovered, or it may be the upper corner of a core without an input one. Conditionally on the centers the second event has probability $2^{-k^d}$ for each of the at most $q$ cores in question. So the error is at most $e^{-c_dR^d}$, and the largest admissible $R$ is at least a constant times $r/(1+\log^*r)$. On $\mathbb T_N$ take $r=\lceil C(\log n)^{1/d}\log^*n\rceil$. Then $\log^*r\le\log^*n$ for large $n$, the error at a site is at most $n^{-2}$ if $C$ is large, and a union bound applies.
\end{proof}

\subsection*{The iterated logarithm is needed}
A valid labeling with large cubes yields a proper coloring of a coarse path with a fixed number of colors. Fast local rules cannot produce such a coloring, by the lower bounds of Linial \cite{linial} and Naor \cite{naor}. We use a form with an explicit error probability. It is essentially due to Holroyd, Schramm and Wilson \cite{hsw}, and we include the proof.

\begin{lemma}\label{lem:color}
Let $Y_1,Y_2,\dots$ be independent and identically distributed and let $F$ be a measurable function of $\ell \ge1$ variables with at most $h$ values. Then
\[
 \PP\{F(Y_1,\dots,Y_\ell )=F(Y_2,\dots,Y_{\ell +1})\}\ \ge\ \frac1{\tow(\ell +C_h)} ,
\]
with $C_h$ depending only on $h$.
\end{lemma}
\begin{proof}
Put $F_\ell =F$ and $c_\ell =h$. Given $F_j$ with at most $c_j$ values, let $p_j=\PP\{F_j(Y_1,\dots,Y_j)=F_j(Y_2,\dots,Y_{j+1})\}$ and, for a threshold $t>0$,
\[
 F_{j-1}(y_1,\dots,y_{j-1})=\{a:\PP\{F_j(y_1,\dots,y_{j-1},Y_j)=a\}>t\}.
\]
This function has at most $c_{j-1}=2^{c_j}$ values. Let $a=F_j(Y_1,\dots,Y_j)$. With probability at least $p_{j-1}-c_jt$ the sets $F_{j-1}(Y_1,\dots,Y_{j-1})$ and $F_{j-1}(Y_2,\dots,Y_j)$ are equal and contain $a$. These events depend on $Y_1,\dots,Y_j$ only. Given these variables, $F_j(Y_2,\dots,Y_{j+1})=a$ with conditional probability above $t$. So $p_j\ge t(p_{j-1}-c_jt)$, where $p_{j-1}$ depends on $t$.

Choose the thresholds as $t_j=\pi_{j-1}/(2c_j)$, where $\pi_0=1$ and $\pi_j=\pi_{j-1}^2/(4c_j)$. The constants $c_j$ and hence $\pi_j,t_j$ are fixed in advance. Since $F_0$ is constant, $p_0=1=\pi_0$, and by induction $p_j\ge\pi_j$. As $c_j\le c_1$ for $j\ge1$, we get $\pi_\ell \ge(4c_1)^{-2^\ell }$. Here $c_1$ is a tower of $\ell -1$ twos with $h$ on top, so $(4c_1)^{2^\ell }\le\tow(\ell +C_h)$.
\end{proof}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:plain}]
Take $t=2r+3$, $M=25t$ as in Section~\ref{sec:profile} and let $\delta$ be global failure on the auxiliary torus. The proof for odd tori in Section~\ref{sec:cubes} applies without modes or ranks. Every valid labeling lifts to finite components of a common core side $k<5t$, visible in output radius $5t$. Lemma~\ref{lem:agree} gives a single $k$ for which success at that scale has probability at least $1-2\delta$, unless $\delta\ge1/4$, when the desired lower bound for $\delta$ is immediate.

First, if $\Lambda_k$ contains only zeros, no side-$k$ core covering zero can pass the input check. Hence $2\delta\ge2^{-(2k+1)^d}$. Second, let $s$ be the largest odd integer at most $k$ and color each of $0,se_1$ by the least layer of a covering core together with that layer's parity bit, with one extra default color. On success at scale $k$ the two colors differ. Indeed, distinct outer cubes in the same layer are disjoint in some coordinate, so their cores are separated by at least $4k+1$ in that coordinate in the periodic lift. If the selected layers agree, the sites lie in the same core and parity alternates over $s$ edges.

Put $a=\lceil r/s\rceil$. Use slabs of width $s$ in direction $e_1$ and full transverse extent, aligned with the two sample points at the starts of consecutive slabs. Each color is the same function of $2a+1$ consecutive iid slabs of inputs and marks. The $2a+2$ slabs used jointly fit since $(2a+2)s\le2r+4s<M$. Apply Lemma~\ref{lem:color} to the unconditional law. We obtain
\[
 2\delta\ \ge\ \frac{1}{\tow(2a+1+C_{2q+1})}.
\]
Let $L_r=1+\log^* r$. For $k\le16r/L_r$ the zero-box bound gives $\delta\ge\exp(-C(r/L_r)^d)$. Otherwise $s\ge k/2$ and $2a+1+C_{2q+1}\le L_r/4+O(1)\le\log^* r-1$ for large $r$. Thus the tower is at most $r$, which gives the same bound.

As in the proof of~\eqref{eq:Din}, a constraint on $\Z^d$ fails with probability at least $\delta/M^d$. Absorb the polynomial factor to get the lower bound for $D_r$. To transfer to $\T_N$ take $r=\lfloor c(\log n)^{1/d}\log^*n\rfloor$. Then $\log^* r=\log^* n+O_d(1)$ for fixed $c>0$, as follows by bounding $r$ between two fixed positive powers of $\log n$. For sufficiently small $c$ the failure probability at one site is at least $n^{-1/2}$. Packing $\lfloor N/t\rfloor^d$ disjoint views bounds global success by a quantity tending to zero. This proves both lower bounds.
\end{proof}

\section{Finite checks of the verifier}\label{sec:tests}

We tested local predicates by encoding them as Boolean satisfiability instances and comparing the verdict to a direct criterion for the specified configurations. The scripts and logs in the ancillary files specify how to generate each test family and the aggregate verdicts. They use Python with \texttt{python-sat} and CaDiCaL 1.5.3. OpenAI Codex and Anthropic's Claude assisted in preparing and running these finite checks. The proofs of locality, the analysis of infinite components and the probability estimates are independent of these tests.

\begin{center}
\begin{tabular}{@{}lrl@{}}
\toprule
Predicate & Tests & Varying data\\
\midrule
Planar shape & 225 & Ordered sides from 1 to 15\\
Planar core OR & 325 & One input one, $k=2,3$\\
Planar size comparison & 630 & $(k,l)$ from $\{1,2,3\}^2$ and offsets\\
Spatial shape & 220 & Sorted triples of sides from 1 to 10\\
Spatial core OR & 125 & One input one, $k=1$\\
Spatial size comparison & 434 & Distinct $(k,l,\text{offset})$ cases\\
Planar rank comparison & 1,370 & Two ranks and an offset, $k=1,2,3$\\
Word circuit & 5,580 & 62 size and parameter choices\\
Two-counter circuit & 7,620 & 127 size and parameter choices\\
Machine input circuit & 510 & $k$ from 2 to 10, designated sites and inputs\\
\bottomrule
\end{tabular}
\end{center}

The isolated shape tests accepted just the cubes of side $5k$ in the indicated ranges. The OR tests included the stop condition. The size comparisons used all-one input and a single direction, accepting iff the sides agree or the second anchor lies outside the first test region. The spatial suite made 446 calls including repeats. A separate exhaustive check of the offset window $[-k-1,2k]^3$ for $k,l\in\{1,2\}$ tested 1,274 triples. All verdicts matched.

The directed rank test uses all-one input, prescribing ranks $i,j$ in two layers. It checks just the first layer's outgoing condition. This accepts iff $i=0$ or the second anchor is in the first test region and $j<i$. For fixed chains with one source at the last cube, $k$ cubes were accepted and $k+1$ rejected for $k=1,2,3$. All these isolated tests disable global coverage. With coverage on, we also fixed a core anchor in layer zero on tori of sides $6,8,10,12$ with two layers and $8,10$ with three layers. The zero input was rejected in each case and a single one at that anchor was accepted.

The word and counter tests use one stopping cube, a direct search for a start in the core and a mix of random and planted inputs. Both verdicts occurred at each tested parameter choice. The two suites in the table omit the side cutoff and allow segments of length up to $2k+1$. At $k\le8$ the second suite varies the first counter's group size as well. These are circuit checks, including cases outside the parameter range of the theorem. An additional 408 one-row tests with $W=\{01\}$ include starts in a zero core that finish outside it. We further tested the second circuit with the prescribed group size $2d=4$ at $k=20$, so $t(k)=20\le k$, with $(A,B,L)=(1,1,0)$ and $(3,2,1)$. The 60 additional inputs gave both outcomes in each setting. All verdicts agreed with direct search.

The last line of the table concerns Section~\ref{sec:q18geom}. We encoded the rules that write $k$ in binary and bring it, with the input word, to the column of the designated site. They were followed by a small machine that accepts if the word spells $k$ in binary. The verdict agreed with a direct test in all cases. Separately we simulated the patches of Section~\ref{sec:q18route} in the plane for $k=5,6,7$, with centers placed by hand and random starts. In all 108 patches, of which 40 were bad, the requirements on layers, ranks and pointers held, and each bad patch had at most one violation.

\clearpage
\begingroup\raggedright
\endgroup

\section*{AI disclosure}
OpenAI Codex and Anthropic's Claude Opus~5.6 were used substantially in this work: for mathematical development, proof checking, literature searches, writing, and the finite checks. They drafted most of the text.

The mathematical contributions of Codex include the scale-selection argument, the bounds uniform in the input bias and the intermediate-radius construction. Those of Claude include the general form of the word tests. The result on polynomial radii, Theorem~\ref{thm:q18}, was obtained by the author. Claude checked its proof and incorporated it into the paper. Both tools wrote verification code.

Google's Gemini was used only to review a draft, and some of its suggestions were adopted after checking. The author takes full responsibility for the content. No AI tool is an author.
\end{document}